\documentclass[11pt,a4paper]{article}
\usepackage{publication_style}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\newtheorem{theorem}{Theorem}[section]
\hypersetup{pdftitle={Grand-canonical Lieb--Oxford optimizers, Morse index and finite-particle convergence},pdfauthor={Kerem Kat}}
\title{Grand-canonical Lieb--Oxford optimizers, Morse index and finite-particle convergence}
\author{Kerem Kat\\[2pt]
 \small Independent Researcher\\
 \small\texttt{keremkat@gmail.com}\\
 \small\href{https://orcid.org/0009-0005-5871-5185}{ORCID iD 0009-0005-5871-5185}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study the optimal three-dimensional Lieb--Oxford constant when
the particle count may fluctuate under a cap on its mean. The
optimum is attained and strictly increases with the cap. Every
maximizing density has compact support and a connected positivity
set. The Morse index of the associated Schr\"odinger operator
bounds from below the number of independent additive constraints
on optimizing configurations. The index diverges along any
sequence of noninteger differentiability points $m\to\infty$ of
the optimum $C(m)$ for which $mC'(m)\to0$.

For the fixed-count constants $C_N$ and $C_*=\sup_N C_N$, we
reduce the upper bound on $\limsup N^{1/3}(C_*-C_N)$ from about
$2.768$ to less than $0.72560$. The same limsup holds under a mean
constraint. At every cap $M>0$ we obtain
$C_*-C(M)<1.9587 M^{-1/3}$. Both estimates use exact rational
computations. From the limiting profiles used to prove index
divergence we construct stationary densities of spatial mean one
whenever the profiles have positive spatial mean with positive
probability. If their expected $4/3$ powers approach one, then
$C_*$ equals the negative energy per particle of the uniform electron gas.
\end{abstract}
\clearpage
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

How do optimizing configurations for the Lieb--Oxford inequality
change as the particle number grows? How rapidly do their energies
approach the optimal universal constant? The fixed-count constant
increases strictly with particle number~\cite[Theorem~1.1]{Ros26},
and its limit is conjectured to coincide with the value for a
uniform electron gas~\cite{LLS22}.

We allow the particle count to fluctuate under a cap on its mean.
This lets us vary the probabilities of whole configurations.
The resulting stability inequality relates the density to constraints
that hold on individual configurations. At large mean counts we
observe the density at the local particle spacing. The same limiting
profiles reveal how the number of constraints grows and how the
finite-particle error depends on spatial averages.

\subsection{Two particle-number constraints}

Let $P$ be a probability law on finite point configurations $X$ in
$\mathbb R^3$, with $K=|X|$ of finite mean. The intensity $\rho$ is
defined by $\mathbb E_P\sum_{x\in X} f(x)=\int f\rho$ for nonnegative
Borel functions $f$. We require a density in $L^1\cap L^{4/3}$.
With unordered pairs and the Coulomb kernel $k(x)=1/|x|$, put
\[
 V(X)=\sum_{\{x,y\}\subset X} k(x-y),\qquad
 D(\rho)=\frac12\iint k(x-y)\rho(x)\rho(y)\,dx\,dy,\qquad
 I=\int\rho^{4/3}.
\]
Write $G(P)=D(\rho)-\mathbb E_P V$ for the negative indirect
energy. In the following suprema take $I>0$ and finite pair energy.
\begin{equation}\label{eq:constants}
 C_N=\sup_{K=N\ {\rm a.s.}}\frac{G(P)}{I},\qquad
 C_*=\sup_{N\ge1}C_N,\qquad
 C(M)=\sup_{\mathbb E_P K\le M}\frac{G(P)}{I}\quad(M>0).
\end{equation}
Thus $C_*<\infty$ by the Lieb--Oxford inequality~\cite{LO81}.
The fixed-count definition agrees with the usual one for symmetric
laws by random labeling. It also gives the usual quantum constant.
Taking the spin-summed squared modulus gives a classical law.
Conversely one may smooth a symmetric law by independent radial
displacements and take the square root of the resulting density
with an antisymmetric sign on the ordering sectors. The smoothed
pair cost converges by Newton's theorem and dominated convergence,
and the densities converge in $L^1\cap L^{4/3}$. If finite kinetic
energy is required, first cut off at large distances and away from
the sector boundaries, then approximate on each sector by smooth
functions and extend antisymmetrically.

In the last supremum the empty configuration
is allowed and no bound is imposed on the realized count.
Under dilation of the configuration by a factor $s>0$ both $G$
and $I$ are divided by $s$.

\subsection{Two main results}

An additive constraint prescribes the sum of a function over the
sites of almost every configuration. We allow this sum to depend
affinely on the count. The first theorem shows that the density
alone can force many such constraints.

\begin{theorem}[Optimizers and Morse index]\label{thm:structure}
For every $M>0$, $C(M)$ is attained and is strictly increasing as a
function of $M$. Every optimizer $P$ has mean count $M$ and a
compactly supported density $\rho=u^3$ with $u$ continuous and
$\{u>0\}$ connected. Define
\[
 \mathcal A=\left\{g\in L^2(u^4dx):
 \sum_{x\in X}u(x)g(x)=\alpha+\beta K\quad P\text{-a.s.}
 \text{ for some }\alpha,\beta\in\mathbb R\right\}.
\]
For $M>1$ let $d_{\rm sym}$ count the independent infinitesimal
rigid motions annihilating the effective potential
$W_{\rm eff}=k*\rho-\tfrac43 C(M)u$ on $\{u>0\}$. Then
\[
 7-d_{\rm sym}\le
 \operatorname{ind}\left(-\Delta-\frac{9\pi}{C(M)}u^2\right)
 \le\dim\mathcal A .
\]
Here the index is the maximal dimension of a negative subspace
of the quadratic form on $\dot H^1(\mathbb R^3)$.
There exist noninteger differentiability points $m_j\to\infty$
of $C$ with $m_j C'(m_j)\to0$. Along every such sequence, for
any choice of optimizers, the index and $\dim\mathcal A$ both
tend to infinity.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:first-mass} and Corollary~\ref{cor:connected}
give the assertions about optimizers. Propositions~\ref{prop:invariant-count}
and~\ref{prop:similarity-index} give the index bounds.
Theorems~\ref{thm:rooted-compactness} and~\ref{thm:infinite-index}
give the sequence and the divergence.
\end{proof}

The second theorem compares the two ways of prescribing particle
number. A random partition controls the error at every mean cap.
Randomly oriented spheroids give a smaller asymptotic coefficient.

\begin{theorem}[Finite-particle error]\label{thm:main}
Let $\mathcal K$ be the cell containing zero at time one in the
isotropic Poisson plane process of Section~\ref{sec:planes},
normalized so that two points at distance $r$ remain together
with probability $e^{-r}$. Put $k_0=\tfrac12\mathbb E|\mathcal K|^{1/3}$.
Let $e_{\rm UEG}$ be the thermodynamic energy per unit volume of
the uniform electron gas at density one and put $g=C_*+e_{\rm UEG}$.
Then $g\ge0$, $k_0<1.23386$ and, with the window constant
$c_{\rm sph}<0.72560$ of Lemma~\ref{lem:spheroids},
\begin{align}
 0&\le C_*-C(M)\le k_0(4/M)^{1/3}<1.9587 M^{-1/3}
 \qquad(M>0), \label{eq:finite}\\
 \limsup_{N\to\infty}N^{1/3}(C_*-C_N)
 &= \limsup_{M\to\infty}M^{1/3}(C_*-C(M))
 \le \frac{c_{\rm sph}}{1+(g/5.2)^3}.
 \label{eq:asymptotic}
\end{align}
In particular equality with $c_{\rm sph}$ in either limsup forces $C_*=-e_{\rm UEG}$.
\end{theorem}

Ganz~\cite[Theorem~11.1]{Ganz} bounded the fixed-count limsup by
$\tfrac34(16\pi)^{1/3}\simeq2.768$. At the same exponent we obtain
an upper bound below $0.72560$, even when $g=0$. Whether the error
has order exactly $N^{-1/3}$ remains open.
The two constants come from different geometries. For finite
$M$ we stop cutting as soon as the mass is small enough.
Asymptotically we can first learn the mean density in a much
larger cell, then use windows of a prescribed volume. A fresh
partition controls those windows whose mass still exceeds $M$.

\subsection{A criterion for equality with the uniform gas}

What would a positive gap $g$ require of the optimizers?
Observe the density from a point sampled with
weight $\rho^{4/3}$ and measure distances in units of the local
particle spacing. The cube root $v$ of the rescaled density then
satisfies $v(0)=1$. This choice of origin favors dense regions.

Section~\ref{sec:profiles} constructs subsequential limits of these
profiles along a sequence of increasing mean counts. We show in
Propositions~\ref{prop:infinite-mass} and~\ref{prop:root-shell}
that even a profile with zero spatial mean must carry infinite
mass, with quantitative restrictions on the gaps between successive
mass levels. On the part
where the spatial mean of $v^3$ is positive, a change of weight and
scale gives a translation-invariant law of mean density one.
We can further condition this law on any translation-invariant
event of positive probability. For every law so obtained,
Theorem~\ref{prop:uniform} gives
\[
 \mathbb E v(0)^3=1,\qquad
 \gamma:=\mathbb E v(0)^4-1\ge (g/5.2)^3 .
\]
Thus if $g>0$, the fourth moment stays uniformly above one even on
rare invariant events. Conversely, to prove $g=0$ it would suffice
to find a sequence of such laws with $\gamma\to0$. Whether such
a sequence exists is open.

The force of this criterion is qualitative. The classical estimate
$C_*\le1.68$~\cite{LO81} and the body-centered cubic trial energy
$-e_{\rm UEG}>1.44$~\cite[(6)]{LLS22} give $g\le.24$.
Thus the relative reduction of $c_{\rm sph}$ in~\eqref{eq:asymptotic}
is below $10^{-4}$. Using the numerical estimate $1.58$
of~\cite[(7)]{LLS22} would put it below $2\cdot10^{-5}$.
Neither estimate of the size of the reduction implies $g>0$.

\subsection{Previous results and strategy}

Di Marino and Lelotte~\cite{DML26} proved compactness of the support
of fixed-count optimizers. Rosenzweig~\cite{Ros26} proved attainment
and strict increase for every fixed particle number. His compactness
argument already allows fluctuating counts in the sectors
$0,\ldots,N$~\cite[Section~3.1]{Ros26}. Here the constraint is on
a real mean, with no bound on the realized count. Saturation of the
constraint and a bound on the count are both conclusions of
Theorem~\ref{thm:first-mass}.
Sections~\ref{sec:attainment} and~\ref{sec:connectedness} prove
attainment at every real mean, strict increase, and connectedness
of the positivity set. A positive multiplier for particle number
confines the particles. At noninteger means the extreme multipliers
of normalized optimizers give the two one-sided derivatives of $C$
(Proposition~\ref{prop:mass-slope}). The second variation under localized
translations, rotations and dilations rules out disconnected components.

Section~\ref{sec:morse} varies the probabilities of configurations.
A bounded relative change $\chi$ induced by a mean-preserving
reweighting has quadratic
cost at least $c_P\|\chi\|_2^5/\|\chi\|_\infty^3$ for an
optimizer-dependent $c_P>0$, with norms weighted by $\rho^{4/3}$.
Any negative subspace of the Schr\"odinger form maps injectively
into $\mathcal A$. The growth of the index follows from integer
counts on shells in Section~\ref{sec:index-divergence}. The
convergence estimates use a separate argument.

Zhang and Yang~\cite[Corollary~4]{ZY} gave a finite approximation of
$C_*$ with a fixed-count error of order $N^{-2/9}$. We follow
Ganz~\cite{Ganz} in stopping a plane partition according
to expected mass. Keeping the random volume of the cell containing
a given point yields~\eqref{eq:finite}. The support theorem for
grand-canonical Coulomb transport~\cite[Theorem~3.15]{DMLN}
then permits completion to a fixed particle count.
The recent preprints~\cite{DML26,Ros26,ZY,Ganz} provide comparisons
and motivation. We prove the estimates needed here independently
of their results.

\subsection{How the limiting profile determines the rate}

Let $\mathbb Q$ be any limiting law constructed in
Section~\ref{sec:profiles}. Write $d^3$ for the spatial mean of
the rescaled density $v^3$ and $\Lambda$ for the mean-count limsup
in~\eqref{eq:asymptotic}. Theorem~\ref{thm:root-rate} gives
\[
 \Lambda\le c_{\rm sph}\,\mathbb E_{\mathbb Q}d^4 .
\]
This leaves two possibilities.

\paragraph{Zero spatial mean almost surely.}
If $\mathbb Q(d>0)=0$, then $\Lambda=0$. By the passage to fixed
count, $C_*-C_N=o(N^{-1/3})$. Infinite total mass is compatible
with this alternative.

\paragraph{Positive spatial mean with positive probability.}
For the unconditioned stationary image of $\mathbb Q$, the change
of scale in Proposition~\ref{prop:root-average} gives
\[
 \mathbb E_{\mathbb Q}d^4
 =\frac{\mathbb Q(d>0)}{1+\gamma}
 \le\frac{1}{1+(g/5.2)^3}.
\]
Thus the same fourth moment that determines the change of sampling
law controls the convergence rate. Section~\ref{sec:uniform}
obtains the inequality by comparing the optimal energies on a
typical cell at the fluctuating density and at density one.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Sections & Main ingredients\\
\midrule
Existence and connectedness & \ref{sec:attainment}--\ref{sec:connectedness}
 & Compactness and local variations\\
Morse index and its growth & \ref{sec:morse}, \ref{sec:index-divergence}
 & Reweighting and integer shell counts\\
Error at every mean cap & \ref{sec:planes}
 & Stopping a Poisson partition\\
Asymptotic error & \ref{sec:profiles}--\ref{sec:rate}
 & Limiting profiles and spheroids\\
Uniform gas criterion & \ref{sec:uniform}
 & Stationarity and energy comparison\\
\bottomrule
\end{tabular}
\end{center}

\part{Structure and stability of optimizers}
\section{Optimizers at fixed mean mass}\label{sec:attainment}

Allowing the particle count to fluctuate has two advantages. We
can restrict a configuration to any region, and we can vary the
mean continuously. The second feature gives a Lagrange multiplier
for the count. Its strict positivity will imply both compact support
and strict increase of the optimal constant.

\begin{theorem}[Attainment and strict increase]\label{thm:first-mass}
The function $C(M)$ is locally Lipschitz and strictly increasing on
$(0,\infty)$, with limits $0$ and $C_*$ at the two ends. For each
$M>0$ the supremum is attained. Every maximizing law has mean $M$
and bounded particle count. Its intensity has compact support and
$u=\rho^{1/3}$ has a Lipschitz representative.
With $a=4C(M)/3$, one has $-\Delta u\le(4\pi/a)u^3$ in distributions.
\end{theorem}

We isolate the step that passes from variations of a law to
inequalities for individual configurations.

\begin{lemma}[Maximizing configurations and insertion]\label{lem:ground-score}
Let $w$ be locally integrable and $E$ a full-measure set of its
Lebesgue points. Write $\mathcal X_E$ for all finite tuples of
distinct points in $E$, including the empty tuple. Put
$F_w(X)=\sum_{x\in X}w(x)-V(X)$. Suppose a law $P$ of finite pair
energy and absolutely continuous intensity maximizes $\mathbb E F_w$
with finite value $A$ among laws of finite mean, finite pair energy
and intensity in $L^1\cap L^{4/3}$ for which the score is integrable.
Then $A\ge0$ and
\begin{equation}\label{eq:ground-score}
 F_w(X)\le A\quad(X\in\mathcal X_E),\qquad F_w(X)=A\quad P\text{-almost surely}.
\end{equation}
The insertion cost
\[
 P_0(y)=\inf_{Y\in\mathcal X_E}
 \left(A-F_w(Y)+\sum_{p\in Y} k(y-p)\right)
\]
satisfies $0\le P_0\le A$, $w\le P_0$ on $E$ and $w=P_0$ almost
everywhere for the intensity of $P$.
\end{lemma}
\begin{proof}
The empty configuration gives $A\ge0$. Replace the points of a
nonempty tuple independently by uniform samples in disjoint balls
of radius $\varepsilon$ about them. The expected one-body terms
converge by differentiation and the pair terms by separation of
the centers. This proves the upper bound. Almost surely all points
belong to $E$ and are distinct, so equality follows by averaging.

The bounds on $P_0$ follow from the score inequality and the empty
competitor. Inserting $y\in E$ into any $Y$ gives $w(y)\le P_0(y)$,
with infinite cost at collisions. If $y$ belongs to a maximizing
tuple, deleting it gives a competitor attaining $w(y)$. Summing
over the points of a sample proves the intensity assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:first-mass}]
\emph{Dependence on the cap.}
By the Hardy--Littlewood--Sobolev inequality and interpolation,
\begin{equation}\label{eq:mass-hartree}
 D(\rho)\le c\|\rho\|_{6/5}^2\le c\|\rho\|_1^{2/3}I
\end{equation}
for an absolute constant $c$. A single point with positive probability
gives $C(M)>0$. Retaining each point independently with probability
$s\in(0,1)$ multiplies the gain $D(\rho)-\mathbb E V$ by $s^2$
and $I$ by $s^{4/3}$. Thus
\[
 s^{2/3}C(M)\le C(sM)\le C(M),
\]
which implies local Lipschitz continuity.

Every fixed-count law is admitted for a large enough cap.
Conversely, for a law with finite expected pair energy, replace
configurations with more than $n$ points or a point outside $B_n(0)$
by the empty configuration. The intensities and expected costs
increase to the original ones, so the quotients converge by monotone
convergence. For fixed $n$, complete each truncated configuration
to $n$ points by adding independent uniform points in a ball of
radius $R$ at distance $R$ from $B_n(0)$. After random relabeling
this gives a canonical law. The extra pair energy, Hartree energy
and power integral are all $O_n(R^{-1})$. Letting $R$ and then
$n$ tend to infinity proves $\sup_M C(M)=C_*$.

\emph{Attainment at the first cap for a given value.}
Fix a value $b$ in the range of $C$, and let $M$ be the least
cap with $C(M)=b$. Such a cap exists by continuity and
\eqref{eq:mass-hartree}. Normalize a maximizing sequence $P_j$
by dilation to $I_j=1$. Its means tend to $M$, since $C(m)<b$
for $m<M$. On a subsequence
\[
 Q_j(R)=\sup_x\int_{B_R(x)}\rho_j
\]
converges for all positive integers $R$. Write $\alpha$ for the
limit of these limits as $R\to\infty$.

If $\alpha=0$, the Hartree contribution from distances below $R$
tends to zero at each fixed $R$. Indeed, tile space by cubes of side
$R$ and apply~\eqref{eq:mass-hartree} in each concentric triple
cube. Their masses tend uniformly to zero and their overlap is
bounded. The remaining contribution is at most $M^2/(2R)$,
contradicting $b>0$.

If $0<\alpha<M$, take integer radii $R_j\to\infty$ so slowly that
$Q_j(R_j)$ and $Q_j(2R_j)$ both tend to $\alpha$. Choose centers
within $1/j$ of attaining the former supremum in mass. Restrict
the configurations separately to the inner ball and to the exterior
of the doubled ball. The intervening annulus has vanishing mass,
so its Hartree energy and cross terms vanish by~\eqref{eq:mass-hartree}
and Coulomb Cauchy--Schwarz. The cross term between the two
retained regions is $O(M^2/R_j)$. All discarded pair costs are
nonnegative, and the two retained power integrals sum to at most
one. Hence $b\le\max\{C(\alpha),C(M-\alpha)\}$, again impossible.

Thus $\alpha=M$. Recenter at balls of fixed radius carrying more
than half the limiting mass. Every ball carrying almost all the mass
must meet these, giving tightness of the intensities. Together with
the mean bound this gives tightness of the laws on the disjoint
union of the symmetric powers of $\mathbb R^3$, with multiplicities
allowed. Pass to a weak limit and also take a weak $L^{4/3}$ limit
of the densities. For the count $K_R$ in a ball of radius $R$,
\[
 \mathbb E_{P_j} K_R(K_R-1)\le4R\,\mathbb E_{P_j}V.
\]
The right side is bounded by the normalization, convergence of
the gains and~\eqref{eq:mass-hartree}. Uniform integrability of
local counts identifies the limiting intensity with the weak
density limit, of mass $M$ by tightness.

The Hartree energies converge. Indeed the tails are uniformly small
by~\eqref{eq:mass-hartree} and tightness. On bounded sets replace
$k(x)=|x|^{-1}$ by $\min(k,L)$. The error is bounded by
$\tfrac12\|(k-L)_+\|_2\|\rho_j\|_{4/3}^2$ by Young's inequality,
and the continuous bounded kernel passes to the limit by weak
convergence of measures. Lower semicontinuity of the pair cost
(infinite at collisions) and of the power integral gives limiting
gain at least $b$ and $0<I\le1$. Hence $I=1$ and the law is optimal.

\emph{The multiplier for particle number.}
Take any optimizer $P$ at this first cap. Its mean must equal $M$.
Set $U=k*\rho$, $a=4b/3$ and $u=\rho^{1/3}$. By mixing $P$ with
a law $P'$ of mean at most $M$ and differentiating the gain minus
$bI$, we see that $P$ maximizes
\[
 L(P')=\mathbb E_{P'}\left[\sum_{x\in X}(U-au)(x)-V(X)\right]
\]
under this constraint. The derivative is $L(P')-L(P)$ by
H\"older's inequality and finiteness of the mixed Hartree energy.
Allow the empty law as well. The supremum of $L$ as a function
of the cap is concave and nondecreasing. It is finite at $M$,
hence finite at every cap by mixing with the empty law. A supporting
slope $\lambda\ge0$ at $M$ makes $P$ a maximizer of
$L(P')-\lambda\mathbb E_{P'}K$ over all finite means.

Apply Lemma~\ref{lem:ground-score} with $w=U-au-\lambda$,
$E$ the common Lebesgue
points of $U,u$ and $A=L(P)-\lambda M$. Deleting a point from
a maximizing tuple gives
\[
 w(x)\ge\sum_{y\in X\setminus\{x\}} k(x-y).
\]
In particular $au\le(U-\lambda)_+$ almost everywhere in space.

\emph{Regularity.}
The last bound gives $\rho\in L^2$. In fact $U\le M+U_{\rm near}$ with
$U_{\rm near}=(k\mathbf 1_{B_1})*\rho\in L^6$ by Young's inequality, since
$k\mathbf 1_{B_1}\in L^{12/5}$. On $\{au>2M\}$ use $au\le2U_{\rm near}$
and elsewhere use $u^3\in L^1$. Consequently $U$ is continuous
and vanishes at infinity, by splitting $k$ into a compactly supported
$L^2$ function and a continuous function vanishing at infinity.
It follows that $\rho$ is bounded, whence $U$ is Lipschitz by
local integrability of $\nabla k$ and boundedness away from the pole.

The insertion cost in the lemma agrees with $w$ where $\rho>0$
and dominates it elsewhere, up to null sets. Hence
\[
 au=(U-\lambda-P_0)_+\quad\text{almost everywhere}.
\]
We have $0\le P_0\le A$. For a competitor of value below
$P_0(y)+1$, the sum of inverse distances is at most $A+1$.
Within distance $1/(2A+2)$ of $y$ its gradient has norm at most
$4(A+1)^2$, by summing the squared inverse distances.
Comparison in both directions gives a Lipschitz bound for $P_0$.
This provides the claimed representative of $u$ and extends the
score inequality to all distinct tuples by continuity.
Each function in the infimum is superharmonic, so $P_0$ satisfies
the superharmonic mean inequality. Thus
$au-U=\max\{-U,-\lambda-P_0\}$ is subharmonic, proving
$-a\Delta u\le4\pi u^3$.

\emph{Strict positivity of the multiplier.}
Suppose $\lambda=0$. Inserting a point into any maximizing tuple
gives
\[
 U(y)\le au(y)+\sum_{x\in X} k(y-x).
\]
Multiply by $R$ and average on $R<|y|<2R$. Each fixed source
contributes the same positive limit, with a uniform bound by
rescaling, so dominated convergence applies to $U$. The term
in $u$ tends to zero by H\"older's inequality and the vanishing
mass of the annulus. Every maximizing tuple therefore has at
least $M$ points. Since $\mathbb E_P K=M$, this forces $K=M$
almost surely. This is impossible for noninteger $M$. It remains
to exclude $\lambda=0$ for integer $M$.

All maximizing tuples of this count lie in one bounded ball.
Otherwise pass to a sequence on which each label either converges
or escapes and at least one escapes. The finite limits are distinct
by the deletion bound, which separates points by at least
$\|U\|_\infty^{-1}$. Each escaping point has $w\le U\to0$, and
dropping its pair costs can only increase the score. The remaining
tuple thus has score at least $A$ and count below $M$, impossible.
If all labels escape, the same comparison gives $0\ge A\ge0$,
making the empty tuple a maximizer despite $M>0$.
Outside the common ball, $u=0$ and the insertion inequality is
an equality in expectation. Almost surely the sample potential
equals $U$ throughout the exterior, by continuity and a countable
dense set. Two such finite configurations must coincide by harmonic
continuation off their union and comparison of the point
singularities. This contradicts absolute continuity of the nonzero
intensity.

Thus $\lambda>0$. The support lies in the compact set
$\{U\ge\lambda\}$, and the separation bound gives a bounded count.
Finally, if a larger cap gave the same value $b$, our optimizer
would have slack there. Mixing it with \emph{any} law of finite mean
would be admissible for sufficiently small mixing weight. The first
variation would then maximize $L$ without a cap, giving
$\lambda=0$, already excluded. Each value is therefore taken at its
first cap only, proving the theorem.
\end{proof}

\subsection{Growth with the mean count}

Write $\mathcal P_m$ for the maximizers
at cap $m>0$ normalized by $I=1$. For $P\in\mathcal P_m$ denote by
$L_P$ the functional $L$ in the proof of
Theorem~\ref{thm:first-mass}, with $b=C(m)$. Define
\[
 \lambda_-(P)=\sup_{Q:\,q>m}\frac{L_P(Q)-L_P(P)}{q-m},\qquad
 \lambda_+(P)=\inf_{Q:\,q<m}\frac{L_P(P)-L_P(Q)}{m-q},
\]
where $q=\mathbb E_Q K$ and each extremum runs over laws $Q$ with finite
pair energy and intensity in $L^1\cap L^{4/3}$, including the
empty law for the infimum. The interval
$[\lambda_-(P),\lambda_+(P)]$ consists precisely of the supporting
prices, i.e., slopes $\lambda$ for which
$L_P(Q)-L_P(P)\le\lambda(q-m)$ for every such $Q$.
Indeed the equal-mean tests hold by the first variation, and the
two endpoint tests are exactly the remaining linear inequalities.
The interval is nonempty by the supporting-line argument in that proof.
In particular $\lambda_+(P)\ge0$. If $\lambda_-(P)\le0$, then zero
would be a supporting slope, which the same proof excludes.

\begin{proposition}[Growth and one-sided derivatives]\label{prop:mass-slope}
On each compact interval $[l,h]\subset(0,\infty)$ there is
$s_{l,h}>0$ such that
\[
 s_{l,h}\le\frac{C(n)-C(m)}{n-m}\le\frac{2C(h)}{3l}
 \qquad(l\le m<n\le h).
\]
At every noninteger $m>0$ the two prices of each $P\in\mathcal P_m$
coincide, say at $\lambda(P)$, and
\[
 C'_-(m)=\min_{P\in\mathcal P_m}\lambda(P),\qquad
 C'_+(m)=\max_{P\in\mathcal P_m}\lambda(P).
\]
Here the subscripts on $C'$ denote the left and right derivatives.
\end{proposition}
\begin{proof}
Thinning gives $C(n)\le(n/m)^{2/3}C(m)$. The upper bound follows
from $(1+x)^{2/3}\le1+2x/3$ for $x\ge0$.
We first record compactness as the cap varies. If $m_j\to m>0$
and $P_j\in\mathcal P_{m_j}$, a subsequence after translations
converges weakly to a law $P\in\mathcal P_m$. Indeed, the compactness
argument of Theorem~\ref{thm:first-mass} uses only bounded masses,
$I_j=1$, convergence of the means to $m$ and convergence of the gains
to $C(m)$. Splitting into limiting masses $\alpha,m-\alpha>0$
still contradicts strict increase by continuity of $C$. The limit
has gain at least $C(m)$ and at most $C(m)I$ with $I\le1$.
Thus $I=1$, so weak $L^{4/3}$ convergence of intensities
is strong by uniform convexity. Interpolation with the uniform
$L^1$ bound gives strong $L^{6/5}$ convergence. Thus the Hartree
energies converge and so do the expected pair energies, by the
identity for the gain. In particular
$L_{P_j}(P_j)\to L_P(P)$, and $L_{P_j}(Q)\to L_P(Q)$ for every
fixed test law $Q$ in the translated coordinates. For the latter
claim use the Coulomb inequality on $L^{6/5}$ and
$|\rho_j^{1/3}-\rho^{1/3}|^4\le|\rho_j-\rho|^{4/3}$.

Now let $m_j<n_j$ tend to the same $m$. Take optimizers at
$m_j$ converging as above and fix a test $Q$ of mean $q>m$ and
intensity $\rho_Q$. Mix $P_j$ with $Q$ in proportion
$t_j=(n_j-m_j)/(q-m_j)$, giving a law of mean $n_j$ with power
integral $I'_j\to1$. The Coulomb quadratic remainder is nonnegative.
For $x,y\ge0$ the remainder of $y^{4/3}$ about $x$ is at most
$|y-x|^{4/3}$ by integrating the difference of the derivatives.
Consequently
\[
 (C(n_j)-C(m_j))I'_j\ge
 t_j\big[L_{P_j}(Q)-L_{P_j}(P_j)\big]
 -C(m_j)t_j^{4/3}\|\rho_Q-\rho_j\|_{4/3}^{4/3}.
\]
Dividing by $n_j-m_j$ and taking the supremum over fixed tests
after passing to the limit bounds the lower limit of the slopes
by $\lambda_-(P)$ from below. In the reverse direction, pass also
to a translated limit $\widetilde P$ of optimizers at $n_j$.
Mix these optimizers with any fixed law of mean $q<m$ in proportion
$(n_j-m_j)/(n_j-q)$. The same inequality with the roles reversed
bounds the upper limit of the slopes by $\lambda_+(\widetilde P)$.
These comparisons hold along the extracted subsequence. A sequence
of slopes tending to zero on $[l,h]$ would have coincident limiting
endpoints by strict increase, contradicting the positive lower
price of its limiting optimizer.

For noninteger $m$, each optimizer has positive probability both
above and below $m$ in the count variable. Conditioning on a count
$k>m$ of positive probability gives a test $P_k$ of finite cost
with intensity bounded by $\rho/P(K=k)$. By~\eqref{eq:ground-score},
$L_P(P_k)-L_P(P)=\lambda(k-m)$ for every supporting price $\lambda$.
Hence the price is unique. Put $D_t=(C(m+t)-C(m))/t$.
With the lower endpoint fixed at $m$ we may use any $P\in\mathcal P_m$
in the lower comparison. Taking a sequence realizing the upper limit
in the upper comparison gives an optimizer $\widetilde P$ with
\[
 \sup_{P\in\mathcal P_m}\lambda(P)\le\liminf_{t\downarrow0}D_t
 \le\limsup_{t\downarrow0}D_t\le\lambda(\widetilde P).
\]
This proves the right derivative formula, including attainment.
Fixing the upper endpoint instead bounds $\limsup_{t\uparrow0}D_t$
by the infimum of prices and $\liminf_{t\uparrow0}D_t$ from below
by the price of a limiting optimizer.
\end{proof}

\begin{corollary}[Derivative of the optimal constant]\label{cor:mass-slope}
At every noninteger differentiability point $M$ of $C$, every
optimizer and every supporting slope above satisfy $\lambda=I C'(M)$.
\end{corollary}
\begin{proof}
Dilating positions by $I$ divides the power integral, the gain and
the functional $L$ by $I$. Thus the normalized price is $\lambda/I$,
which equals $C'(M)$ by Proposition~\ref{prop:mass-slope}.
\end{proof}

\section{Connectedness by localized variations}\label{sec:connectedness}

This section establishes a further property of every optimizer.
The partition estimate in Section~\ref{sec:planes} can be read
directly after Section~\ref{sec:attainment}.

If the density has two components, we can translate, rotate and
dilate one component almost independently of the other. The trace
of the Coulomb Hessian vanishes off the diagonal. Summing second
variations therefore controls the cost of localizing these motions
by the density in the transition region.

Use $b=C(M)$ and any optimizer with the compactness, regularity
and separation already proved. Write $d\mu=u^4\,dx$ and use the
signed measure
\[
 d\eta(x,y)=\rho(x)\rho(y)\,dx\,dy-
 \mathbb E\sum_{i\ne j}\delta_{(x_i,x_j)} ,
\]
where the sum is ordered. Set $k(r)=|r|^{-1}$ and $H=\nabla^2 k$
off zero. For real smooth $f$ put
\[
 J(f)=\tfrac12\iint f(x)f(y)k(x-y)\,d\eta-b\int f^2\,d\mu .
\]
For an indicator this is exactly the gain minus the local cost of
restricting the law. For general $f$ the local term is quadratic.

\begin{proposition}[Localization by second variation]\label{prop:loc-loss}
In coordinates relative to any origin put $c=4b/9$ and
\[
 L=\int|\nabla f|^2d\mu,\qquad
 R=\int |x|^2|\nabla f|^2d\mu,\qquad
 T=\int |x|^2\sum_{j=1}^3|\nabla(x_j f)|^2d\mu .
\]
Then
\begin{equation}\label{eq:loc-loss}
 \left|2J(f)+c\int f\,x\cdot\nabla f\,d\mu\right|
 \le c\left(\sqrt{LT}+R\right).
\end{equation}
In particular for $0\le f\le1$ and $0<m_f=\int f\rho\le M$,
\[
 (b-C(m_f))\int f^{4/3}d\mu
 \le b\int(f^{4/3}-f^2)d\mu+
 \tfrac c2\left(\sqrt{LT}+R+\left|\int f\,x\cdot\nabla f\,d\mu\right|\right).
\]
\end{proposition}
\begin{proof}
Let $Q(v)$ be the second derivative of $bI-D+\mathbb E V$
under transport by $x\mapsto x+t v(x)$, and $Q(v,w)$ its
polarization. Fields can be cut off smoothly outside a neighborhood
of the compact support. These variations preserve the mean count,
so $Q\ge0$. With $\delta v=v(x)-v(y)$,
\[
 Q(v)=\frac b9\int\left[(\operatorname{div}v)^2+
 3\operatorname{tr}((Dv)^2)\right]d\mu
 -\tfrac12\iint (\delta v)^T H(x-y)\delta v\,d\eta.
\]
Indeed the local Jacobian factor is $\det({\rm Id}+tDv)^{-1/3}$,
and the differentiated interaction is dominated by a constant
times $k$ since the fields are Lipschitz. This uses the ordinary
off-diagonal Hessian throughout.

Let $A_0={\rm Id}$ and $A_j x=e_j\times x$ for the three coordinate
vectors $e_j$. Two trace cancellations give
\begin{equation}\label{eq:motion-traces}
 \sum_{j=1}^3Q(f e_j)=cL,\qquad
 \sum_{j=0}^3Q(f A_jx)=cR .
\end{equation}
For the second, $\sum_{j=0}^3(A_j z)(A_j z)^T=|z|^2 {\rm Id}$
with $z=\delta(fx)$, so $\operatorname{tr}H=0$ kills the
interaction. In the local term substitute
$Dv=fA_j+(A_jx)(\nabla f)^T$. The $f^2$ and $f\nabla f$
terms cancel since $\sum A_j^2=-{\rm Id}$ and only $A_0$ has
nonzero trace. The remaining integrand before the factor $b/9$
is $4|x|^2|\nabla f|^2$. The first identity follows directly.

The key is to recover the Coulomb kernel from the mixed variations.
With $p=\nabla f$, one has
\[
 Q(fx)-\sum_{j=1}^3 Q(f e_j,f x_j x)
 =-2J(f)-c\int f\,x\cdot p\,d\mu .
\]
Indeed the tensor difference
$\delta(fx)\delta(fx)^T-\delta f\,\delta(fxx^T)$ equals
$f(x)f(y)(x-y)(x-y)^T$, and $r^TH(r)r=2k(r)$.
The local integrands before multiplication by $b/9$ are respectively
$18f^2+12f\,x\cdot p+4(x\cdot p)^2$ and
$16f\,x\cdot p+4(x\cdot p)^2$.
Now $0\le Q(fx)\le cR$ and $\sum_j Q(f x_jx)\le cT$ by
\eqref{eq:motion-traces} with scalar fields $f$ and $x_j f$.
Cauchy--Schwarz for the positive form proves~\eqref{eq:loc-loss}.
Finally retain sites independently with probabilities $f(x)$.
The gain is $J(f)+b\int f^2d\mu$ while the local power integral
is $\int f^{4/3}d\mu$. The definition of $C(m_f)$ gives the claim.
\end{proof}

By Proposition~\ref{prop:mass-slope} the last inequality in
Proposition~\ref{prop:loc-loss} gives a bound linear in the removed
mass. Indeed one can replace $b-C(m_f)$ on the left by
\[
 (M-m_f)\min\left\{s_{M/2,M},\frac{C(M)-C(M/2)}{M}\right\}.
\]
For $m_f<M/2$ this follows from monotonicity. The constant is
uniform over optimizers at fixed $M$ and may degenerate as $M\to\infty$.

\begin{corollary}[Connectedness]\label{cor:connected}
For every optimizer the positivity set $\{u>0\}$ is connected.
\end{corollary}
\begin{proof}
Suppose $\Omega$ is one of two or more components. Let
$f_\epsilon$ be its indicator convolved with a smooth probability
density supported in the ball of radius $\epsilon$, obtained by
rescaling a fixed bump. Wherever $\nabla f_\epsilon\ne0$, one has
$u=O(\epsilon)$ since $u$ vanishes on $\partial\Omega$.
As $|\nabla f_\epsilon|=O(\epsilon^{-1})$ and the support of $u$
is compact, $L,R=O(\epsilon^2)$ and $T=O(1)$. The right side
of the last inequality in Proposition~\ref{prop:loc-loss} thus
tends to zero by Cauchy--Schwarz and dominated convergence.
Indeed $f_\epsilon$ tends to $\mathbf1_\Omega$ wherever $u>0$.
The left side tends to $(b-C(\int_\Omega\rho))\int_\Omega u^4>0$
by Theorem~\ref{thm:first-mass}, a contradiction.
\end{proof}

\section{Stability and Morse index}\label{sec:morse}

Moving sites detects disconnected components. Changing the
probabilities of whole configurations tests a different property.
An admissible reweighting cannot produce a negative direction of
the quadratic form for the loss. Projecting a negative subspace
onto the orthogonal complement of the attainable perturbations
therefore preserves its dimension. Each independent direction in
that complement gives an additive constraint.

\subsection{Neutral modes of reweighting the law}

Fix an optimizer at any cap $M>0$, put $b=C(M)$,
$a=4b/3$, $c=4b/9$ and $d\mu=u^4dx$. Let $\mathcal R$ be the
closed subspace of $L^2(\mu)$ generated by $\chi=\sigma/\rho$ on
$\Omega=\{u>0\}$, where $\sigma$ is the signed intensity of $hP$
with $h$ bounded and $\mathbb E h=\mathbb E(Kh)=0$.
Here $K$ again denotes the count. With $U=k*\rho$,
$W_{\rm eff}=U-au$ and $w=W_{\rm eff}-\lambda$, the ground
score $F_w$ of Lemma~\ref{lem:ground-score} equals its maximum
$A$ almost surely. All sampled sites are differentiability points
of $W_{\rm eff}$ almost surely, so the score is stationary in every site.

On the full space $L^2(\mu)$ consider the quadratic form
\[
 q(\chi)=c\|\chi\|_{L^2(\mu)}^2-2D(\rho\chi).
\]
For a perturbation induced by $h$, this is the second derivative of
$bI-G$ along $(1+th)P$. Thus $q\ge0$ on $\mathcal R$.
Indeed, both signs of small $t$ are admissible, the pair term is
affine and $|\sigma|\le\|h\|_\infty\rho$ permits differentiation
of the local power. The inequality extends by continuity since $\rho\chi$ is supported on a fixed
compact set with $L^2$ norm at most $\|u\|_\infty\|\chi\|_{L^2(\mu)}$.

\begin{theorem}\label{thm:neutral}
If $\chi\in\mathcal R$ and $q(\chi)=0$, then for some constant $d$,
with $\sigma=\rho\chi$ and $U_\sigma=k*\sigma$,
\[
 U_\sigma-c u\chi=d\quad\text{a.e. on }\Omega,\qquad
 -\Delta U_\sigma=(4\pi/c)u^2(U_\sigma-d)
 \quad\text{on }\mathbb R^3 .
\]
Every bounded such $\chi$ vanishes. In particular every bounded
count-preserving reweighting that changes the intensity has strictly
positive quadratic cost.
\end{theorem}
\begin{proof}
First take $\chi$ from a bounded score $h$ as above. Reweight by
$1+sh$ and transport all sites by $x\mapsto x+t v(x)$ for a smooth
compactly supported field $v$. The loss $bI-G$ is nonnegative with value zero at the origin.
Its derivatives through order two exist by the change of variables
for the power integral, separation of sites and the Lipschitz bound
on differences of the transporting field in both Coulomb integrals.
The Hessian of loss is positive
semidefinite. Its diagonal entries are $q(\chi)$ and $Q(v)$.
The mixed derivative of the negative loss is
\[
 \int \rho v\cdot\nabla U_\sigma+
 a\int\sigma v\cdot\nabla u+c\int u\sigma\operatorname{div}v
 =\int \rho v\cdot\nabla(U_\sigma-c u\chi),
\]
where the last derivative acts by parts. Indeed the Hartree term
also contributes $\int\sigma v\cdot\nabla U$. Subtracting the
pair derivative leaves $a\int\sigma v\cdot\nabla u$ in its place
by site stationarity of $F_w$. Differentiating the Jacobian factor
gives the divergence term. Thus the square of this expression is
bounded by $q(\chi)Q(v)$. The integrated expression is continuous
in $L^2(\mu)$, by the local integrability of $\nabla k$ and the
compact support bounds. Hence it vanishes for every neutral mode
in the closure. On compact subsets of $\Omega$ we may test with
$v=\psi/\rho$ for smooth compactly supported $\psi$, by Lipschitz
approximation in $H^1$. Connectedness proves the constant identity.
The equation follows from $-\Delta U_\sigma=4\pi\sigma$.

Suppose $\chi$ bounded. The potential is continuous, and
$|U_\sigma-d|\le c\|\chi\|_\infty u$ on $\overline\Omega$,
so its boundary value is $d$. Also $\int\sigma=0$ by passage to
the limit. If $d>0$, the exterior potential is strictly positive
on every large enclosing sphere by the maximum principle and
decay. This contradicts zero spherical mean by Newton's formula.
The same reasoning excludes $d<0$. Thus $d=0$ and $U_\sigma$
vanishes outside $\overline\Omega$ by the maximum principle.

For completeness a compactly supported solution of this last
equation vanishes. It belongs to $H^2$ by Fourier transformation
since its Laplacian is in $L^2$. Set $F=e^{\tau x_1}U_\sigma$.
Integration by parts gives
\[
 \|(4\pi/c)u^2 F\|_2^2
 =\|(-\Delta-\tau^2)F\|_2^2+4\tau^2\|\partial_1 F\|_2^2 .
\]
On a fixed slab containing the support, the one-dimensional
Poincar\'e inequality forces $F=0$ for large $\tau$.
\end{proof}

\begin{remark}[Control at small mass]
Strictness does not give a uniform spectral gap. When $0<M\le1$,
replacing the law by a single point with probability $M$ and the
same intensity eliminates every pair, so an optimizer has $K\le1$.
Every bounded $\chi$ with $\int\rho\chi=0$ is then realized by
$h(\{x\})=\chi(x)$ and $h(\varnothing)=0$. Take
$\sigma=3\rho+x\cdot\nabla\rho$ and $\chi=\sigma/\rho$ on $\Omega$.
This mode has zero mass and belongs to $\mathcal R$ by truncation
and recentering, since $u^2\chi=3u^2+3u\,x\cdot\nabla u$ is bounded.
It is nonzero by testing $\sigma$ against $|x|^2$. Scaling gives
$U_\sigma=U+x\cdot\nabla U$ and the one-site ground condition
makes $U-au$ constant on $\Omega$. Thus $U_\sigma-cu\chi=U-au$
there. Integrating against $\sigma$ gives $q(\chi)=0$, so this
mode is necessarily unbounded. It does not supply a neutral mode
at higher mass.
\end{remark}

\begin{theorem}[Quantitative stability]\label{thm:coercivity}
For each optimizer $P$ there is $c_P>0$ such that every nonzero
$\chi\in\mathcal R\cap L^\infty(\mu)$ satisfies
\[
 q(\chi)\ge c_P\,\frac{\|\chi\|_{L^2(\mu)}^5}{\|\chi\|_\infty^3}.
\]
\end{theorem}
\begin{proof}
Normalize $\|\chi\|_{L^2(\mu)}=1$ and write $H=\|\chi\|_\infty$.
Under the isometry $\chi\mapsto u^2\chi$ the Coulomb term has
kernel $u(x)u(y)/|x-y|$, square integrable on the bounded support.
Thus on $\mathcal R$ the nonnegative operator representing $q$
is $c$ times the identity minus a compact operator. Its null space
$N$ is finite dimensional and $q(\chi)$ bounds a positive constant
times the squared distance to $N$. If the projection onto $N$ has
norm below $1/2$ this suffices, since $H\ge I^{-1/2}$.

For $h\in N$ with norm between $1/2$ and $1$, the function
$F_h=U_{\rho h}-d_h$ from Theorem~\ref{thm:neutral} is continuous.
Indeed $\rho h$ belongs to $L^2$ on a compact set. The map
$h\mapsto F_h$ is linear and continuous there in the uniform norm
by finite dimensionality. Some point of $\partial\overline\Omega$
has $F_h\ne0$. Otherwise the exterior and compact support arguments
of that theorem would give $h=0$. Every neighborhood of this
point meets both $\Omega$ and the open complement of
$\overline\Omega$. An isolated zero of $u$ could fail this
condition, but it lies in the interior of $\overline\Omega$.

In a ball about this point $|F_h|\ge\delta>0$, also for modes in
a neighborhood of $h$. Inside the ball choose a smaller ball in
$\Omega$ and another outside $\overline\Omega$. Parallel segments
joining corresponding points of two transverse disks in these
balls start where $u$ is bounded below and end where $u=0$.
On each segment, for all sufficiently small $t>0$, the portion
where $t<u<2t$ has length at least $t/\operatorname{Lip}(u)$.
A finite cover of the compact set of modes makes $\delta$, the
upper threshold for $t$ and the lower bound for the disk areas
uniform. Take $h$ to be the projection of $\chi$ and $t=\eta/H$
with a fixed sufficiently small $\eta>0$. On this layer
$|h|=|F_h|/(cu)\ge 2H$ almost everywhere. Consequently
\[
 \|\chi-h\|_{L^2(\mu)}^2
 \ge \int_{\rm layer}u^2|F_h|^2/(4c^2)\,dx
 \ge C t^3
\]
for a constant $C>0$ depending on the optimizer. Rescaling gives
the stated estimate.
\end{proof}

\subsection{Counting constraints by negative directions}
\begin{proposition}\label{prop:invariant-count}
Let $\mathcal A=\mathcal R^\perp$, $\kappa=4\pi/c=9\pi/b$
and $I=\int u^4$. Let $i$ be the Morse index of $-\Delta-\kappa u^2$,
the maximal dimension of a subspace of $\dot H^1(\mathbb R^3)$
on which $\int|\nabla\phi|^2-\kappa\int u^2\phi^2$ is negative
definite. Then $i\le\dim\mathcal A$ and
\[
 \mathcal A=\left\{g\in L^2(\mu):
 \sum_{x\in X}u(x)g(x)\in\operatorname{span}\{1,K\}
 \text{ in }L^2(P)\right\},
\]
and
\[
 i\ \ge\
 \frac{\kappa^{3/2}(2/3)^{5/2}}{15\pi^2}
 \frac{I^{5/2}}{(\int u^2)^{3/2}\|u\|_\infty^4}.
\]
\end{proposition}
\begin{proof}
Pair $g$ against $\chi$ to get the expectation of the displayed
sum times $h$. The sum lies in $L^2(P)$ by the count and density
bounds. Bounded scores are dense in the orthogonal complement of
$1,K$ by truncation followed by projection, proving the description.

The Coulomb Dirichlet identity gives
$|\int\phi\rho\chi|^2\le (2D(\rho\chi)/(4\pi))\int|\nabla\phi|^2$.
Thus for compactly supported $H^1$ functions
\[
 \|\Pi_{\mathcal R}(\phi/u)\|_{L^2(\mu)}^2
 \le\kappa^{-1}\int|\nabla\phi|^2 .
\]
The ratio is only used on $\Omega$. The estimate extends to
$\dot H^1$ by Sobolev embedding and $u\in L^3$. Thus
$\phi\mapsto\Pi_{\mathcal A}(\phi/u)$ is injective on any
negative subspace, proving the upper bound.

For the lower bound equip $\dot H^1$ with its Dirichlet norm.
The map $B\phi=\phi/u$ into $L^2(\mu)$ is compact by local Rellich
compactness and the bounded support and height of $u$.
The spectral subspace $\mathcal E$ of $BB^*$ for eigenvalues
strictly above $\kappa^{-1}$ has dimension $i$, since $B^*B$
has the same nonzero spectrum with multiplicities. On its orthogonal
complement the operator bound gives
$\|\Pi_{\mathcal E^\perp}B\phi\|^2\le\kappa^{-1}\int|\nabla\phi|^2$.
Complexify by taking real and imaginary parts and use $\phi=u e^{ip\cdot x}$. Since
$a\int|\nabla u|^2\le4\pi I$ by testing the subsolution inequality
in Theorem~\ref{thm:first-mass} with $u$,
\[
 \|\Pi_{\mathcal E} e^{ip\cdot x}\|_{L^2(\mu)}^2
 \ge \left[\tfrac23 I-\kappa^{-1}|p|^2\int u^2\right]_+ .
\]
Integrate in $dp/(2\pi)^3$.
Each orthonormal basis vector $g$ contributes
$\int u^8|g|^2\le\|u\|_\infty^4$ by Plancherel. Radial integration
yields the bound.
\end{proof}

\subsection{Euclidean symmetries and a Morse index obstruction}
\label{sec:bridge-ground}

Suppose $M>1$. In particular this includes the first cap at
which $C(M)$ reaches any prescribed value between $C(1)$ and
$C_*$. Set $s=\dim\operatorname{span}\{1,K\}$ in $L^2(P)$.
Let $d_{\rm sym}$ be the dimension of
the space of infinitesimal rigid motions $v(x)=p+\omega\times x$
satisfying $v\cdot\nabla W_{\rm eff}=0$ almost everywhere on $\Omega$.

\begin{proposition}\label{prop:similarity-index}
One has
\[
 d_{\rm sym}\in\{0,1,3\},\qquad
 7-d_{\rm sym}\le i\le\dim\mathcal A,
 \qquad \dim\mathcal A\ge 6-d_{\rm sym}+s.
\]
If $d_{\rm sym}=3$, $W_{\rm eff}$ is locally radial about a common centre on $\Omega$
away from that centre, and $\dim\mathcal A\ge5$ even at fixed count.
In particular a fixed-count optimizer at this cap requires at least five independent
additive constraints. Unless $W_{\rm eff}$ is locally radial about a common
centre it requires at least six and has Morse index at least six.
\end{proposition}
\begin{proof}
The motions annihilating $W_{\rm eff}$ form a Lie algebra, by taking
commutators of distributional derivatives inside $\Omega$. Projection
to $\omega$ is injective. Indeed, if a nonzero translation $e$
annihilates $W_{\rm eff}$, local mollification makes $W_{\rm eff}$ constant on
segments parallel to $e$ inside $\Omega$. Choose a maximizing
sample with at least two sites in $\Omega$, possible since $M>1$.
By stationarity,
\[
 0=\sum_i(e\cdot x_i)(e\cdot\nabla W_{\rm eff}(x_i))
   =-\sum_{i<j}\frac{|e\cdot(x_i-x_j)|^2}{|x_i-x_j|^3}.
\]
Moving one site a little parallel to $e$ now strictly lowers
its pair costs with unchanged external value. The image of the projection is closed under
cross products, giving the three possibilities for $d_{\rm sym}$.
The $6-d_{\rm sym}$ independent scores $v\cdot\nabla W_{\rm eff}$ have zero sum by
stationarity. To turn a site score into an element of $\mathcal A$, divide
by $u$ on $\Omega$. Bounded scores give square integrability
since $\int u^2<\infty$. The scores $1$ and $w+x\cdot\nabla W_{\rm eff}$
sum to $K$ and $A$ by homogeneity of the pair cost. Here $A>0$,
since deletion at a site with a partner gives $w>0$ and its
singleton is a competitor. Adding these scores gives $6-d_{\rm sym}+s$.

If $d_{\rm sym}=3$ write the translation part as $p=L\omega$. Closure under
brackets gives
$L(\omega\times\eta)=L\omega\times\eta+\omega\times L\eta$.
The right side equals
$((\operatorname{tr}L){\rm Id}-L^T)(\omega\times\eta)$
by differentiation of the cross product transformation rule.
Taking the trace and substituting back shows $L$ is skew, so
$L\omega=-\omega\times x_0$ for a fixed $x_0$. All angular
derivatives about $x_0$ vanish. Thus on each small polar coordinate
patch in $\Omega$ one has $W_{\rm eff}=F(r)$ with $r=|x-x_0|$, by Lipschitz
regularity. At fixed count the dilation score
$w+(x-x_0)\cdot\nabla W_{\rm eff}$ cannot be a combination of the constant
and the three translation scores. Otherwise on the patch
\[
 F(r)+rF'(r)=c_0+F'(r)p_0\cdot(x-x_0)/r
\]
for constants $c_0,p_0$. A nonzero $p_0$ forces $F'=0$ almost
everywhere by angular variation. For $p_0=0$ one has
$F=c_0+c_1/r$. Both alternatives make $W_{\rm eff}$ harmonic on the patch. This is
impossible at fixed count greater than one. Indeed choose a
maximizing sample with one site in the patch. Holding all other
sites fixed, the score as a function of this site is harmonic
locally, hence constant by the maximum principle. After a small
move of this site the sample still maximizes, but the force at
a second site changes because $x\mapsto x/|x|^3$ is injective.
This contradicts stationarity there.

For the index, put $\sigma_v=\operatorname{div}(\rho v)$,
$\chi_v=\sigma_v/\rho$ on $\Omega$ and $c=4b/9$. Then
$\chi_v\in L^2(\mu)$ since $u^2\chi_v=3u v\cdot\nabla u$.
Rigid invariance of the kernel gives
$k*\sigma_v=v\cdot\nabla U$ by integration by parts. Hence
\[
 q(\chi_v)=-\int\sigma_v(v\cdot\nabla W_{\rm eff}).
\]
We claim this is strictly negative unless $v\cdot\nabla W_{\rm eff}=0$.
Let $T_t$ be the rigid flow of $v$, and $Y$ any smooth vector field
compactly supported inside $\Omega$. Consider the expected ground
score at $T_t(( {\rm Id}+rY)X)$. It is maximal at $(t,r)=(0,0)$.
The pair term is independent of $t$. Differentiating first in $t$
and then in either variable gives Hessian entries
\[
 H_{tt}=-\int\sigma_v(v\cdot\nabla W_{\rm eff}),\qquad
 H_{tr}=-\int\operatorname{div}(\rho Y)(v\cdot\nabla W_{\rm eff}).
\]
Indeed the first derivative in $t$ pairs $v\cdot\nabla W_{\rm eff}$ with
the transported density. The latter is continuously differentiable
in $L^1$ by $\rho\in W^{1,1}$ and compact support, using smooth
approximation. The first derivative in $r$ of the external term
likewise pairs $\nabla W_{\rm eff}$ with the transported density times the
smooth Eulerian velocity. Thus the Hessian exists with no classical
second derivatives of $W_{\rm eff}$. Separation permits differentiation of the
pair cost. If $H_{tt}=0$, negative semidefiniteness forces $H_{tr}=0$
for all $Y$. Testing with $Y=Z/\rho$ by local Lipschitz approximation
for arbitrary smooth compactly supported $Z$ in $\Omega$ shows
$v\cdot\nabla W_{\rm eff}$ is constant there by connectedness. Its integral
against $\rho$ is zero by stationarity, proving the claim.

The resulting $6-d_{\rm sym}$ negative directions for $q$ are orthogonal
for this form to $1$, since $q(1,\chi_v)=-\int\rho v\cdot\nabla W_{\rm eff}=0$.
Moreover $q(1)=cI-2D(\rho)<0$ since $D(\rho)\ge bI$.
For any nonzero $\chi$ in the resulting span put $\phi=k*(\rho\chi)$.
Then
\[
 \frac1{4\pi}\int|\nabla\phi|^2=\int\rho\chi\phi>
 c\int u^4\chi^2,\qquad
 \left(\int\rho\chi\phi\right)^2
 \le\int u^4\chi^2\int u^2\phi^2 .
\]
Thus these potentials give $7-d_{\rm sym}$ negative directions for the
Schr\"odinger form. The other inequality follows from Proposition~\ref{prop:invariant-count}.
\end{proof}

\part{Localization and convergence}
\section{Stopping a Poisson plane partition}\label{sec:planes}

A cut can lower the gain by separating particles from the surrounding
density. The useful feature of random planes is that the instantaneous
loss is bounded by half the expected particle count, independently of
the shape of the region being cut. We give the argument in the
normalization of~\eqref{eq:constants} and retain the distribution of
the cell volume throughout.

Take a Poisson process of planes $\{x:x\cdot\omega=s\}$ with intensity
$2\,dt\,d\omega\,ds$, where $t>0$, $s\in\mathbb R$ and $d\omega$ is
uniform probability on the unit sphere. Keep every plane up to time
$t$. The rate of separation of $x$ and $y$ is
$2\int |(x-y)\cdot\omega|\,d\omega=|x-y|$. Thus the cell $C_t(x)$
containing a fixed point $x$ has law $x+t^{-1}\mathcal K$, with
$\mathcal K=C_1(0)$, and
\[
 \mathbb E|\mathcal K|=\int_{\mathbb R^3} e^{-|z|}\,dz=8\pi.
\]
We use cell interiors and ignore boundaries of zero volume. Almost
surely $\mathcal K$ contains a neighborhood of zero and its outer
radius has exponential tails. Indeed the number of planes meeting
a ball of radius $r$ at time one has mean $4r$. To enclose the cell,
require a plane at distance at most $r$ with outward normal in each
of six small cones about the signed coordinate axes. The probability
of failure is at most $6e^{-cr}$ for some $c>0$, and on success
the cell lies in $B_{2r}$ if the cones are sufficiently narrow.

\subsection{The cost of cutting}

For a boundedly supported intensity write $m(D)=\int_D\rho$,
$I_D=\int_D\rho^{4/3}$ and $G_D=G(P|_D)$, where $P|_D$ is the
law of $X\cap D$. Define the deficit $\Delta_D=C_* I_D-G_D$,
nonnegative by Theorem~\ref{thm:first-mass}. The planes are
independent of the particle law. Stop subdividing each cell as
soon as its mass is at most $M$. Denote the stopped partition by
$\mathcal P_M$, and the cell of $x$ by $D_M(x)$.

\begin{lemma}[Loss under stopping]\label{lem:stop}
For a compactly supported intensity and finite expected pair energy,
put
\[
 A(t)=\int\rho(x)\,\mathbb P\{m(C_t(x))>M\}\,dx .
\]
Then
\begin{equation}\label{eq:stop}
 \mathbb E\sum_{D\in\mathcal P_M}\Delta_D
 \le C_* I-G(P)+\tfrac12\int_0^\infty A(t)\,dt .
\end{equation}
\end{lemma}
\begin{proof}
For a fixed list of distinct sites $x_i$ with signs $s_i=\pm1$,
the expected sum of the signed pair energies inside the cells is
\[
 F(t)=\sum_{i<j}s_i s_j\frac{e^{-t|x_i-x_j|}}{|x_i-x_j|},
 \qquad
 F'(t)=\frac12\sum_i s_i^2-
 \frac12\mathbb E\sum_C\left(\sum_{x_i\in C}s_i\right)^2 .
\]
The second equality follows by expanding the squares. Apply this
calculation on a region $D$ to two independent samples with opposite
signs. They have no common site almost surely. The expected initial
energy is $-2G_D$, since the cross interaction has expectation
$2D(\rho\mathbf1_D)$. At later times we get the corresponding sum
over subcells. Thus a further time $\delta$ of cutting increases the
expected sum of deficits by at most $\delta m(D)/2$.

First inspect the mass only at times $j\delta$, $j\ge0$. At an
inspection the expected mass still being cut is $A(j\delta)$,
since a subcell of a frozen cell cannot have mass greater than $M$.
Independence of increments and summation give a loss at most
\[
 \tfrac12\delta\sum_{j\ge0} A(j\delta)
 \le \tfrac12\delta\int\rho+\tfrac12\int_0^\infty A(t)\,dt .
\]
On a ball containing the support, the maximal cell diameter tends
to zero almost surely. For any prescribed positive distance, the
compact family of pairs at least that far apart has a finite cover
by neighborhoods each separated by an open family of planes of
positive rate. Eventually a plane from each family has appeared.
Absolute continuity of the mass integral gives finite stopping time
on the support. The sum of absolute gains is dominated by
$D(\rho)+\mathbb E V$, so one can pass to infinite inspection time.
Only finitely many planes hit the ball up to one unit of time
after the last stopping event. Almost surely their arrival times
are distinct. A mesh finer than their minimum spacing and shorter
than one thus detects each relevant cut before the next one.
It gives exactly the first-passage partition on the support. Letting
$\delta$ decrease to zero proves~\eqref{eq:stop}.
\end{proof}

\subsection{Retaining the volume of the cell}

Write $Z=|\mathcal K|$. For any cell of volume $V$ and mass $w$,
\[
 w\mathbf1_{\{w>M\}}\le \tfrac43(w-M/4)_+
 \le \tfrac43\int_{\rm cell}(\rho-M/(4V))_+ .
\]
At each fixed point the volume of the containing cell has law
$Z/t^3$. Summing first and then integrating in time gives
\begin{equation}\label{eq:active}
 \int_0^\infty A(t)\,dt
 \le \frac43\int dx\,\mathbb E\int_0^\infty
        (\rho(x)-Mt^3/(4Z))_+\,dt
 =(4/M)^{1/3}\mathbb E Z^{1/3} I .
\end{equation}
Every stopped cell satisfies $\Delta_D\ge(C_*-C(M))I_D$.
Apply Lemma~\ref{lem:stop} to the optimizers of
Theorem~\ref{thm:first-mass} and let their means tend to infinity.
This proves~\eqref{eq:finite}.

\begin{corollary}[Fractional mean]\label{cor:fractional}
Put $\alpha=M-\lfloor M\rfloor$ and
$M'=\min\{\lceil M\rceil,M+3\alpha(1-\alpha)\}$.
Then $C_*-C(M)\le k_0(4/M')^{1/3}$.
In particular the bound uses $\lceil M\rceil$ when $\alpha\ge1/3$.
\end{corollary}
\begin{proof}
For $w\ge0$ put $e(w)=\{w\}(1-\{w\})$, with braces denoting the
fractional part. An integer count $K$ of mean $w$ has variance at
least $e(w)$, since $(K-\lfloor w\rfloor)(K-\lfloor w\rfloor-1)\ge0$.
By concavity on each unit interval the infimum of $w+3e(w)$
over $w>M$ is approached at $M$ or at the next integer. All
later integer values are larger. Thus this infimum is $M'$, so
\[
 (w-e(w))\mathbf1_{\{w>M\}}\le\tfrac43(w-M'/4)_+ .
\]
In Lemma~\ref{lem:stop}, the square of the difference of the two
counts in an uncut cell has expectation twice the variance. If
planes hit a ball enclosing the support at rate $R$, an active cell
of mass $w$ remains uncut on the support for time $s$ with
probability at least $e^{-Rs}$. Keeping this contribution to the
squared counts gives a loss over a step of length $\delta$ at most
$\delta(w-e(w))/2+R\delta^2w/2$. The total error from the last term
tends to zero by the mesh estimate and~\eqref{eq:active}.
The sum of $(w-M'/4)_+$ over all cells of the full partition
decreases under refinement and includes every active cell.
The upper sums therefore converge to the integral of
$\mathbb E\sum_D(w_D-M'/4)_+$, a decreasing integrable function
of time. Cellwise Jensen bounds this integral from above by
the corresponding density integral in~\eqref{eq:active}, before
the factor $4/3$, with $M'$ in place of $M$. This inequality can
be strict. The stopping threshold remains $M$.
\end{proof}

\subsection{The volume of the zero cell}

The mean volume alone gives a poor estimate of the cube root.
We estimate the volume lost as one moves all the faces inward.
The first two contact moments let us implement this comparison
using only one-dimensional integrals.

\begin{lemma}[Inner parallel bodies]\label{lem:volume}
The plane cell satisfies $k_0<1.23386$, hence
$4^{1/3}k_0<1.9587$.
\end{lemma}
\begin{proof}
For the zero cell $C$ of volume $V$ put
$\langle F\rangle=\mathbb E[F(C)/V]$. Then
$\langle V^2\rangle=8\pi$ and $2k_0=\langle V^{4/3}\rangle$.
Split the following integral at $s=V$ to check the identity
\[
 V^{4/3}=\frac4{27}\int_0^\infty
 [V^2-(V-s)_+^2]s^{-5/3}ds,\qquad
 (V-s)_+^2\ge 2(V-s)T-T^2\quad(T\ge0).
\]
We approximate the hinge by observables of the cell eroded by $t$.
Integrate over points $x$ of the cell at distance at least $t$
from every plane to form a column $X$ with integrand
\[
 \left(1,\sum_i b_i,\sum_{i\ne j}b_i b_j H(\omega_i\cdot\omega_j)\right)^t,
 \quad b_i=\epsilon^{-1}\mathbf1_{[t,t+\epsilon]}(\operatorname{dist}(x,i)),
 \quad H(z)=((1-z)/2)^7 .
\]
Here $\omega_i$ points from the cell to plane $i$ along its normal.
Take $T=c^tX$ for a nonnegative vector $c$.

The hinge estimate now requires just three moments. Indeed
\[
 \langle 2(V-s)T-T^2\rangle
 =2c^t(\langle VX\rangle-s\langle X\rangle)
   -c^t\langle XX^t\rangle c .
\]
The three moments correspond to an eroded point paired with an
ordinary point, a single eroded point, and two eroded points,
respectively. We can choose the erosion depth and the weights separately
on each interval of $s$. Appendix~\ref{app:erosion} evaluates the
moments in the limit $\epsilon\downarrow0$ and bounds the integral
by exact rational computation. After the factor $2/27$ for $k_0$,
the resulting upper bound gives both inequalities.
\end{proof}

\subsection{Completion to exactly \texorpdfstring{$N$}{N} particles}

For $N\ge6$ put $M_N=N-\lceil\sqrt{2N}\rceil>1$.
An optimizer at $M_N$ minimizes the mean pair cost among all
grand-canonical laws with its intensity, since the intensity fixes
both the mean and the denominator. The intensity is finite and the
minimum cost is finite. Thus by~\cite[p.~28, Theorem~3.15, (45)]{DMLN}
the count is almost surely at most
\[
 M_N+\tfrac12(\sqrt{8M_N-7}-1)\le N .
\]
The diffuse completion used in Theorem~\ref{thm:first-mass} gives
$C(M_N)\le C_N$. Since $M_N/N\to1$, the fixed-count limsup is at most
the mean-count limsup. Conversely $C(M)\ge C(\lfloor M\rfloor)
\ge C_{\lfloor M\rfloor}$ for $M\ge1$. Since $\lfloor M\rfloor/M\to1$,
the two limsups agree.

\section{The profile seen from a typical spatial point}\label{sec:profiles}

A large optimizer can contain regions with very different particle
spacings. To compare them, sample the origin with the weight appearing
in the denominator of the Lieb--Oxford quotient, and measure distances
in units of the local spacing. We first show that the resulting
densities admit limits. We use these limits twice.
Integer counts constrain the mass in distant annuli and force
the Morse index to diverge even for profiles of zero spatial mean.
For the convergence rate we instead change the sampling weight to
recover translation invariance wherever the limiting mean density
is positive. The following table distinguishes the laws used in
this second argument.
Here $d^3$ denotes the large-scale average of $v^3$, whose
existence we prove in Proposition~\ref{prop:root-average}.
\begin{center}
\begin{tabular}{@{}lp{.45\linewidth}p{.37\linewidth}@{}}
\toprule
Law & Observation rule & Normalization or property\\
\midrule
$\mathbb Q_j$ & Sample $x$ with density $\rho^{4/3}/I$ and rescale at the local spacing.
 & $v(0)=1$.\\[3pt]
$\mathbb Q$ & Take a subsequential limit in the topology of local uniform convergence.
 & $v(0)=1$ and $v>0$ everywhere almost surely.\\[3pt]
$\mathbb S$ & Weight by $d^4/\mathbb E_{\mathbb Q}d^4$ and send $v$ to $v(\cdot/d)/d$.
 & Stationary with spatial mean of $v^3$ equal to one.\\[3pt]
$\mathbb T$ & Optionally condition $\mathbb S$ on an invariant event of positive probability.
 & Still stationary with $\mathbb E_{\mathbb T}v(0)^3=1$.\\
\bottomrule
\end{tabular}
\end{center}
The last two rows require $\mathbb Q(d>0)>0$.

\subsection{Local compactness and positivity}

\begin{theorem}[Profiles at the local spacing]\label{thm:rooted-compactness}
There are noninteger differentiability points $m_j\to\infty$ of $C$
with $m_j C'(m_j)\to0$. Along any such sequence choose arbitrary
optimizers from Theorem~\ref{thm:first-mass}. For each optimizer,
sample $x$ with density $u^4/I$, where $u=\rho^{1/3}$, and set
\[
 h=u(x),\qquad v(z)=u(x+z/h)/h .
\]
The laws $\mathbb Q_j$ of $v$ are tight for locally uniform convergence
on $\mathbb R^3$. Under any weak limit $\mathbb Q$, almost every
profile is locally Lipschitz, strictly positive everywhere and
satisfies $v(0)=1$. Moreover, with $B_R$ the ball about zero,
\begin{equation}\label{eq:profile-maximal}
 \mathcal M(v)=\sup_{R>0}\frac{1}{|B_R|}\int_{B_R}v^3,\qquad
 \sup_j\mathbb E_{\mathbb Q_j}\mathcal M(v)^{4/3}
   +\mathbb E_{\mathbb Q}\mathcal M(v)^{4/3}<\infty .
\end{equation}
\end{theorem}

\begin{proof}
\emph{Selection and normalization.}
By Theorem~\ref{thm:first-mass}, $C$ is increasing, locally Lipschitz
and bounded above by $C_*$.
Thus $\int_1^\infty C'(m)\,dm<\infty$, and divergence of
$\int_1^\infty dm/m$ gives the required sequence. For each optimizer
write $a=4C(m_j)/3$ and $\lambda=IC'(m_j)$ as in
Corollary~\ref{cor:mass-slope}. The values of $a$ are bounded above
and away from zero. The price in the new units is $\ell=\lambda/h$,
with $\mathbb E_x\ell=m_j C'(m_j)\to0$.

Fix $3<q<4$ and let $\mathcal H$ denote the centered Hardy--Littlewood
maximal operator over balls. The random variable
$B=\mathcal H(u^q)(x)/h^q$ is the supremum of the averages of $v^q$
on balls about zero. The strong maximal inequality gives
\[
 \mathbb E_x B^{4/q}
 =\frac1I\int_{\{u>0\}}\mathcal H(u^q)^{4/q}
 \le C_q .
\]
Since $\mathcal M(v)^{4/3}\le B^{4/q}$ by Jensen, and
$\mathcal M$ is lower semicontinuous on nonnegative continuous
profiles, this proves~\eqref{eq:profile-maximal} for any limit.

\emph{A bound on compact sets.}
Fix an upper bound on $B$. The inequality
$-\Delta v\le(4\pi/a)v^3$ follows by scaling
Theorem~\ref{thm:first-mass}. To bound $v$ on $B_R$, maximize
$(R+1-|z|)v(z)$ on $\overline B_{R+1}$ at $z_0$ and put $H=v(z_0)$.
If the maximum is at least two, then $v\le2H$ on $B_{1/H}(z_0)$.
There $v+C H^3|z-z_0|^2$ is subharmonic for a uniform constant $C$.
The mean inequality on $B_{\epsilon/H}(z_0)$ gives mean at least
$H/2$ for $v$ when $\epsilon>0$ is fixed sufficiently small.
Thus $\int_{B_{R+1}}v^q\ge c H^{q-3}$ by Jensen for some $c>0$.
The bound on $B$ controls $H$, hence also the maximum and
$\sup_{B_R}v$.

\emph{Uniform local regularity.}
For each fixed root $x$, take an independent configuration $X$ of
the optimizer. With $k(z)=|z|^{-1}$ and $U=k*\rho$, put
\[
 Y=h(X-x),\qquad
 W(z)=\sum_{p\in Y} k(z-p)-\frac{U(x+z/h)-\lambda}{h}.
\]
The intensity of $Y$ is $v^3\,dz$, so $\mathbb E_X W(z)=\ell$
at each fixed $z$. Insertion and deletion in the maximizing score
of Theorem~\ref{thm:first-mass} give almost surely
\[
 W(z)\ge-av(z)\quad(z\notin Y),\qquad
 W_p(p)\le-av(p)\quad(p\in Y),\qquad
 W_p=W-k(\cdot-p),
\]
where the value at $p$ omits its pole. If $v\le H$ on $B_r(p)$,
averaging the first inequality on its boundary and using the second
at $p$ gives
\[
 \sum_{\substack{p'\in Y\setminus\{p\}\\ d=|p'-p|<r}}
       (1/d-1/r)\le 1/r+aH+2\pi H^3r^2/3 .
\]
Indeed Newton's formula gives the spherical mean of $W$ as
$W_p(p)+1/r$ minus the sum on the left plus
$\int_{B_r(p)}(k(z-p)-1/r)v(z)^3\,dz$.
Taking $r=1$ gives uniform positive separation for sites in each
fixed compact set.

Consequently, for sites $p$ in a given compact set there is a common
$0<r<1$ for which $B_{2r}(p)$ contains no other site. On
$\partial B_r(p)$ the same mean formula bounds the mean of $W_p$
from above, while $W_p\ge-av-1/r$ there. Its mean absolute value
is thus bounded. In $B_r(p)$ the function
\[
 W_p+k*(v^3\mathbf1_{B_r(p)})
\]
is harmonic. The added potential and its gradient are uniformly
bounded by local integrability of $k$ and $|\nabla k|$. The Poisson
formula now bounds $|W_p|+|\nabla W_p|$ uniformly on $B_{r/2}(p)$.

Moving $p$ alone shows that $W_p+av$ has a local minimum at $p$.
The finite profiles are Lipschitz, and almost surely every site is
a differentiability point of $v$ by absolute continuity of the
intensity. The bound on $|\nabla W_p(p)|$ thus controls $|\nabla v|$
almost everywhere for $v^3\,dz$. On $\{v=0\}$ the gradient vanishes
wherever it exists. We conclude that the profiles have uniform
local Lipschitz bounds, by mollification on slightly larger balls.

\emph{Passage to the limit.}
Arzel\`a--Ascoli and the moment bounds give joint tightness of
$(v,B,\ell)$. In any joint subsequential limit $\ell=0$ almost surely.
Almost every triple in the limit can be approximated by a sequence
of actual triples of increasing indices, since every neighborhood
of a support point has positive probability eventually. Along such
a sequence, $B$ stays bounded, so the limit is locally Lipschitz
and has value one at zero.

To exclude zeros we only need the fields of the finite optimizers.
Fix $z$. The separation and the uniform bound on $W_p$ give a
$\delta>0$ independent of the index such that $B_\delta(z)$
contains at most one site and any such site forces $W(z)\ge1$.
Indeed take $\delta<r/2$ and $1/\delta$ larger than the remainder
bound plus one, using the compact set $\overline B_1(z)$.
For the finite profiles,
\[
 \int_{B_\delta(z)}v^3
 =\mathbb P_X(Y\cap B_\delta(z)\ne\varnothing)
 \le\mathbb E_X[W(z)+av(z)]=\ell+av(z).
\]
If the limiting profile vanishes at $z$, passage to the limit shows
that it vanishes on the whole ball. The zero set is both open and
closed and excludes the origin, proving strict positivity.
\end{proof}

\subsection{Infinite mass and sparse shells}

Two finite-system constraints persist in the limit. The second
variation rules out finite total mass. The insertion inequality
then limits how slowly the mass can cross a gap between integers.
Neither argument requires a limit of the random electric fields.

\begin{proposition}\label{prop:infinite-mass}
For every limiting law of Theorem~\ref{thm:rooted-compactness},
almost surely $\int_{\mathbb R^3}v^3=\infty$.
\end{proposition}
\begin{proof}
Fix a profile and a deterministic approximating sequence as in the
passage to the limit above. Write $v_j$ for the finite profiles and
$a_j=4C(m_j)/3\to a_*=4C_*/3$. Suppose $M_0=\int v^3<\infty$.
Then $v$ is bounded. Indeed $-\Delta v\le(4\pi/a_*)v^3$
distributionally by local convergence. If $v(y)\ge1$, maximize
$(2-|z-y|)v(z)$ on $\overline B_2(y)$. The maximum is at least two,
so the subharmonic mean estimate in the compactness proof gives a
ball of radius $\epsilon/H$ inside $B_2(y)$ with mean at least
$H/2$, where $H$ is the value of $v$ at the maximizing point.
By Jensen this forces a fixed positive mass in $B_2(y)$.
Consequently $v<1$ outside a compact set and $\int v^4<\infty$.

Take a smooth cutoff $0\le f\le1$ equal to one on the unit ball
and zero outside the ball of radius two. Apply the last estimate
of Proposition~\ref{prop:loc-loss} with $f_R(z)=f(z/R)$ in the
coordinates of each finite root. In these coordinates the particle
intensity is $v_j^3\,dz$ and the measure in the variation is
$v_j^4\,dz$ after removing a common factor equal to the scale $h$.
Indeed $L,T$ acquire opposite extra factors $h^2,h^{-2}$.
For fixed $R$, pass to the limit using local convergence and
continuity of $C$ at the positive mass $\int f_Rv^3$. The left side
is at least
\[
 (C_*-C(M_0))\int f_R^{4/3}v^4 .
\]
This tends to a strictly positive number by strict increase.
On the other hand, writing $E_R=\int_{|z|>R}v^4$, we have
$L=O(R^{-2}E_R)$ and $T=O(R^2\int v^4)$. All remaining terms on
the right are $O(E_R)$ since they are supported in the transition
annulus. This contradiction proves the assertion.
\end{proof}

\begin{proposition}[Integer counts on sparse shells]\label{prop:root-shell}
For almost every profile in Proposition~\ref{prop:infinite-mass},
write $a_*=4C_*/3$ and at every center $y$ and radius $R>0$ put
$m(R)=\int_{B_R(y)}v^3$ and $s=m(2R)-m(R)$. Write
$\theta=m(R)-\lfloor m(R)\rfloor$. Then
\[
 2\theta(1-\theta)\le 2s+
 \frac{6a_*}{2\pi}\left(\frac{28\pi}3\right)^{2/3}s^{1/3}.
\]
In particular $\limsup_{R\to\infty}s$ has a universal positive
lower bound, even at zero spatial mean. No such profile is $o(1/|z|)$ at infinity.
More generally, for $0<\alpha<1/2$ and an integer $n\ge0$, let
$m(r_1)=n+\alpha$, $m(r_2)=n+1-\alpha$. The logarithmic width
$L=\log(r_2/r_1)$ satisfies
\[
 \alpha\le\frac{a_*}{2\pi}(1-2\alpha)^{1/3}
 (4\pi)^{2/3}(3/2+6/L)L^{-1/3}.
\]
\end{proposition}
\begin{proof}
Along the same sequence, the fields $W_j$ and configurations
$Y_j$ used in the proof of Theorem~\ref{thm:rooted-compactness}
satisfy $\mathbb E_X|W_j|\le\ell_j+2a_jv_j$ by the insertion
bound and the expectation identity. Thus for compactly supported
$C^{1,1}$ tests $\phi$, the equation
$-\Delta W_j=4\pi(Y_j-v_j^3\,dz)$ gives
\[
 \mathbb E_X\left|\int\phi\,(dY_j-v_j^3\,dz)\right|
 \le\frac{1}{4\pi}\int (\ell_j+2a_jv_j)|\Delta\phi| .
\]
The right side tends to $(a_*/(2\pi))\int v|\Delta\phi|$.
Smooth approximation is valid by local integrability and uniformly
bounded second derivatives. For the first estimate take $\phi$ equal
to one inside $B_R(y)$, zero outside $B_{2R}(y)$ and
$1-3t^2+2t^3$ between, with $t=|z-y|/R-1$. There
$R^2\Delta\phi=-6+24t^2/(1+t)$ increases from $-6$ to $6$.
Apply H\"older on the shell and replace
$\phi$ by the inner ball indicator at expected cost at most
$2s_j$, using subscripts for the corresponding ball masses and fractional
parts of the finite profiles. An integer count of mean $m_j(R)$
has mean absolute deviation at least $2\theta_j(1-\theta_j)$ by the affine minorant on integers
through the two adjacent values of the absolute deviation.
Pass to the limit, using continuity of the periodic function
$\theta(1-\theta)$ even at integer masses.
Continuity, strict positivity and infinite total mass give radii
tending to infinity at which $\theta=1/2$, proving the assertions.

For the second estimate take the same cubic on the shell from
$r_1$ to $r_2$ with $t=\log(|z-y|/r_1)/L$. Now
$|\Delta\phi|\le |z-y|^{-2}(3/2+6/L)/L$, whose $L^{3/2}$ norm
on the shell is at most $(4\pi)^{2/3}(3/2+6/L)L^{-1/3}$.
Write $N_i=Y_j(B_{r_i}(y))$, $Z=\int\phi\,dY_j$ and
$\mathbb E_X Z=n+\beta$ for each large $j$. Then $0<\beta<1$. Since $N_1\le Z\le N_2$ and the counts
are integral,
\[
 (Z-n-\beta)_+\ge(1-\beta)(N_1-n)_+,\qquad
 (n+\beta-Z)_+\ge\beta(n+1-N_2)_+ .
\]
Adding expectations gives at least
$\min\{m_j(r_1)-n,n+1-m_j(r_2)\}\to\alpha$.
The limiting field estimate
and H\"older on the shell of mass $1-2\alpha$ finish the proof.
\end{proof}

\subsection{Divergence of the Morse index}\label{sec:index-divergence}

The same count gaps give a link to Section~\ref{sec:morse}.
Even when the spatial mean vanishes, a limiting profile cannot
be stable outside a compact set.

\begin{theorem}\label{thm:infinite-index}
Almost surely the form of $-\Delta-\kappa_*v^2$, with
$\kappa_*=9\pi/C_*$, has infinite Morse index on compactly supported
tests. Along the optimizing sequence of Theorem~\ref{thm:rooted-compactness},
both the finite indices and the dimensions of the spaces
$\mathcal A$ tend to infinity.
\end{theorem}

If the index were finite, every sufficiently distant annulus would
be stable. Stability places an upper bound on the mass of such an
annulus. Integer counts give a competing lower bound while the
mass of the growing ball lies between consecutive integers. We
compare the bounds on the same logarithmic interval.

Fix a typical limiting profile and an approximating sequence as in
Proposition~\ref{prop:infinite-mass}. Put $a_*=4C_*/3$.
Write $m(r)=\int_{B_r}v^3$, $\theta_r=m(r)-n$ and let $V_r$
be the spherical mean of $v$.

\begin{lemma}[A common inverse radius for a count gap]\label{lem:gap-radius}
For each integer $n\ge0$ there is a single
$q\ge0$ such that throughout $0<\theta_r<1$,
\[
 1/r-a_*V_r/\theta_r\le q\le 1/r+a_*V_r/(1-\theta_r).
\]
\end{lemma}
\begin{proof}
Take $r<s$ in the gap and first work with the finite
profiles above, suppressing the subscript $j$. For $N_t=Y(B_t)$
put $D=1/r-1/s$, $Z=D^{-1}\int_r^s N_t\,dt/t^2$ and
$\beta=\mathbb E Z-n$. By Newton's theorem the spherical means
of $W-\ell$ differ by $D(Z-n-\beta)$. Each has expectation zero
and is bounded below by $-b_t=-av_{\rm av}(t)-\ell$, where
$v_{\rm av}$ is the finite profile's spherical mean.

Take a top event of probability $\theta_r$ for $N_r$, splitting
ties by a uniform mark. There the integral of $N_r-n$ is at
least $\theta_r$. Indeed either $N_r\ge n+1$ on the event or
the complement contributes nonpositively. Use $Z\ge N_r$ and
the mean-zero identity on the complement at $r$ to obtain
\[
 D(1-\beta)\le (1-\theta_r)b_r/\theta_r+b_s .
\]
On a bottom event of probability $1-\theta_s$ for $N_s$,
the integral of $N_s-n$ is nonpositive by the same reasoning.
Using $Z\le N_s$ gives $D\beta\le b_r+\theta_s b_s/(1-\theta_s)$.
Add the bounds and pass to the limit. The left endpoint of the
interval at $r$ is at most the right endpoint at $s$. The reverse
comparison follows from $1/s<1/r$. Thus all intervals intersect
pairwise, including $[0,\infty)$. Since each radius gives a compact
interval, the whole family has a common point.
\end{proof}

Since $d\theta_r/d\log r$ is $4\pi r^3$ times the spherical
mean of $v^3$, Jensen's inequality now gives
\[
 \frac{d\theta_r}{d\log r}\ge\frac{4\pi}{a_*^3}
 \big[\theta_r(1-qr)_++(1-\theta_r)(qr-1)_+\big]^3 .
\]

\begin{lemma}[Mass in a stable annulus]\label{lem:stable-annulus}
If the form of $-\Delta-\kappa_*v^2$ is nonnegative on tests
supported outside some ball, then for every fixed $A<B$,
\[
 \limsup_{R\to\infty}[m(Re^B)-m(Re^A)]
 \le 4\pi(3/(8\kappa_*))^{3/2}(B-A+32/9)
 <.0418(B-A+32/9)
\]
where the last estimate uses $C_*\le1.68$.
\end{lemma}
\begin{proof}
Testing stability with $v\psi$ and the distributional inequality
$-\Delta v\le(\kappa_*/3)v^3$ with $v\psi^2$ gives
\[
 \frac{2\kappa_*}{3}\int v^4\psi^2\le\int v^2|\nabla\psi|^2
\]
for compactly supported Lipschitz cutoffs there.
Put $t=\log(r/R)$, $h=rv/\sqrt{3/(8\kappa_*)}$,
$\psi=\sqrt r f(t)$. In $dt$ times spherical probability this reads
$\int h^4 f^2\le 4\int h^2(f'+f/2)^2$.
For any fixed interval $[A,B]$ take $f=1$ there,
$e^{(t-A)/6}$ to its left and $e^{-(t-B)/2}$ to its right.
Cut off each tail after length $T$ by multiplying over the next
unit of length by the square of the remaining distance.
For fixed $T$ this is admissible for all large $R$.

On the interval $h^3-\tfrac32(h^4-h^2)\le1$. Outside, maximizing
over $h^2$ bounds the contribution by $6(f'+f/2)^4/f^2$,
taken as zero where $f=0$. The left exponential integrates to
$32/9$, the right contributes zero and the two terminal pieces
cost $O(e^{-T/3})$. Letting first $R$ and then $T$ tend to infinity
and returning to $v$ gives the claimed bound.
\end{proof}

\begin{lemma}[Incompatibility with exterior stability]\label{lem:gap-contradiction}
For the limiting profile $v$, every exterior region admits a
compactly supported negative test.
\end{lemma}
\begin{proof}
Suppose instead that Lemma~\ref{lem:stable-annulus} applies.
We choose the middle mass so that even the largest increments
allowed by stability keep both ends of the interval in one count
gap. The same $q$ from Lemma~\ref{lem:gap-radius} must then work
on both sides of the middle radius.

Since $m$ is continuous, strictly increasing and unbounded, take
$R$ with $m(R)=n+.74$ and let $n\to\infty$. Write $t=\log(r/R)$.
On $-4\le t\le1.5$ the mass increment is below $.379$,
and on $0\le t\le1.5$ it is below $.212$ for all large $n$.
The left endpoint has mass above $n+.74-.379>n$ and the right
endpoint has mass below $n+.74+.212<n+1$. Put $b=qR$.
Integrating the differential inequality backwards and forwards,
respectively, gives lower bounds on the two increments
\[
 L(b)=.74-(.74^{-2}+2.23 X)^{-1/2},\qquad
 U(b)=.26-(.26^{-2}+2.23 Y)^{-1/2},
\]
where $X=\int_{-4}^0(1-be^t)_+^3dt$ and
$Y=\int_0^{1.5}(be^t-1)_+^3dt$. Here $8\pi/a_*^3>2.23$.
The first bound decreases and the second increases.
Here is the rational comparison. For $b>0$ use
\[
 Y\ge\frac{(4.48b-1)_+^4-(b-1)_+^4}{4\cdot4.48b}
\]
by integrating in $be^t$ up to $4.48b$. This gives $U(2.5)>.212$.
For $0\le b\le2.5$, putting $z=\min(b,1)$, use
\[
 X\ge4-\log\max(1,b)-3z+3z^2/2-z^3/3 .
\]
Replace the logarithm at $1.3,2,2.5$ by $.27,.70,.92$ respectively,
valid by the exponential series. Substitution and squaring give
$L(b_2)+U(b_1)>.379$ for every consecutive pair in
\[
 0,\ .6,\ .7,\ .8,\ 1,\ 1.3,\ 2,\ 2.5 .
\]
If $b\ge2.5$ the right increment alone is too large. For all
smaller $b$ the sum of the increments exceeds the bound for the
whole interval. This proves the contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:infinite-index}]
Lemma~\ref{lem:gap-contradiction} supplies arbitrarily many
negative tests with disjoint compact supports, by choosing each
outside a ball containing all previous supports. Their span is
negative definite.

If a subsequence of optimizers had bounded index,
take a further subsequence with a limiting rooted law and couple
the profiles for local uniform convergence. The index is unchanged
by translation and the chosen dilation. Any finite collection of
disjoint compactly supported negative tests for a limiting profile
remains negative for all sufficiently late profiles, a contradiction.
Proposition~\ref{prop:invariant-count} now gives the dimension claim.
\end{proof}

\subsection{Changing the observation point}

Write $D_{z,h}v=v(z+\cdot/h)/h$ for $h>0$ and let
$R_zv=D_{z,v(z)}v$ whenever $v(z)>0$. Moving the origin to $z$
multiplies distances by $v(z)$ and divides heights by $v(z)$
(Figure~\ref{fig:root}). Thus the old origin has new coordinate
$-v(z)z$. The different powers in the next identity come from
sampling the first point by the power integral and the second
by the mass.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{output/figures/change-of-root.png}
\caption{Changing the observation point from $0$ (circle) to
$e_1/2$ (diamond) for $u(x)=6/(2+4|x-e_1/2|^2)$. Along the first
axis, $v(te_1)=3/(2+(t-1)^2)$ and $(R_{e_1}v)(se_1)=9/(9+2s^2)$
with $s=3(t-1)/2$. The marked points move from one to $3/2$
units apart. This example illustrates the change of scale alone.}
\label{fig:root}
\end{figure}

\begin{proposition}[Change of root]\label{prop:root-transfer}
For every limiting law $\mathbb Q$ of Theorem~\ref{thm:rooted-compactness}
and every nonnegative Borel function $F$ of a profile and a vector,
\begin{equation}\label{eq:root-transfer}
 \mathbb E_{\mathbb Q}\int v(z)^3 F(v,z)\,dz
 =\mathbb E_{\mathbb Q}\int v(z)^4 F(R_zv,-v(z)z)\,dz .
\end{equation}
\end{proposition}
\begin{proof}
For finite optimizers set $y=x+z/u(x)$. The left side for
$\mathbb Q_j$ integrates the test with weight
$I^{-1}u(x)^4u(y)^3\,dx\,dy$. Interchanging $x$ and $y$ gives
the right side, with zero integrand where an endpoint has zero density.

First multiply a bounded continuous test by a continuous cutoff in
$(z,v(z))$ supported on $|z|\le L$ and $\delta\le v(z)\le H$
for some $0<\delta<H$. On the right, $(R_zv)(-v(z)z)=1/v(z)$,
so there $1/H\le v(z)\le1/\delta$ and $|z|\le HL$ on the support.
Each integral is therefore a bounded continuous function of the
profile for local uniform convergence. This gives the identity
in the limit for these tests. For each fixed cutoff the two finite
measures agree on bounded continuous functions and hence on Borel
sets. Increase the cutoffs to one and use strict positivity.
\end{proof}

\subsection{Stationarity after rescaling}

For a limiting profile define its large-scale density by
\[
 d=d(v)=\left(\limsup_{R\to\infty}
            \frac1{|B_R|}\int_{B_R}v^3\right)^{1/3}.
\]
It is measurable by continuity in the radius, and
$\mathbb E_{\mathbb Q}d^4<\infty$ by~\eqref{eq:profile-maximal}.
Moving the root in unscaled coordinates leaves the limsup unchanged,
by inclusions between balls of radii $R-|z|$ and $R+|z|$. Thus
$d(D_{z,h}v)=d(v)/h$.

The normalization $v(0)=1$ singles out the observation point.
On $d>0$ we can instead use the spatial scale $d$, which is
unchanged by translation. The factor $d^4$ below compensates
for sampling with the fourth power of the original height.
At the new origin the height is $1/d$.

\begin{proposition}[Spatial averages]\label{prop:root-average}
For each bounded convex body $K$ with zero in its interior,
\[
 \lim_{R\to\infty}\frac1{R^3|K|}\int_{RK}v^3=d^3
 \quad\text{for }\mathbb Q\text{-almost every }v .
\]
If $\mathbb Q(d>0)>0$, weight $\mathbb Q$ by
$d^4/\mathbb E_{\mathbb Q}d^4$ and take the image under
$v\mapsto D_{0,d}v$. The resulting law $\mathbb S$ is translation
invariant and satisfies
\begin{equation}\label{eq:stationary-profile}
 \mathbb E_{\mathbb S}v(0)^3=1,\qquad
 \mathbb E_{\mathbb S}v(0)^4=
 \frac{\mathbb Q(d>0)}{\mathbb E_{\mathbb Q}d^4}.
\end{equation}
\end{proposition}
\begin{proof}
On $d=0$ the convergence follows by enclosing $K$ in a ball.
On $0<d<\infty$ use the test
\[
 F(v,z)=d^7 v(z)^{-3}\varphi(d\,z) f(D_{z,d}v)
\]
in~\eqref{eq:root-transfer}, with zero elsewhere. Here $f$ is bounded continuous and
nonnegative, and $\varphi$ is nonnegative continuous with compact
support. After moving the root, $d$ becomes $d/v(z)$, and
$D_{-v(z)z,d/v(z)}R_zv=D_{0,d}v$. Changing variables to $w=d\,z$
and writing $T_w=D_{w,1}$ gives
\[
 \int\varphi(w)\mathbb E_{\mathbb S} f(T_wv)\,dw
 =\mathbb E_{\mathbb S} f(v)\int\varphi(-w)\,dw .
\]
Both sides are finite by the fourth moment of $d$. Continuity in
$w$ gives invariance for every translation. The fourth moment
in~\eqref{eq:stationary-profile} follows from the original
normalization $v(0)=1$.

We include the averaging argument since the invariant law need
not be ergodic. Write $A_R f$ for the average of $f(T_zv)$ over
$z\in RK$. At $p=4/3$ we have
$\|\sup_R A_R|f|\|_{L^p(\mathbb S)}\le C_K\|f\|_{L^p(\mathbb S)}$.
Indeed take $K\subset B_L$, restrict to $R\le N$, and use
invariance to average the $p$th power over translates by $B_{LN}$.
For each profile apply the Euclidean maximal inequality to the
function $z\mapsto f(T_zv)$ restricted to $B_{2LN}$, dominating
the averages over translates of $RK$ by the corresponding ball
averages times $|B_L|/|K|$. Integrating over $\mathbb S$ and using
invariance again costs only the volume ratio eight in the $p$th
power. Let $N$ grow.

The averages converge almost surely on invariant $L^2$ functions
by Fubini, and on differences $g-g\circ T_y$ for bounded $g$ since
$|(RK+y)\triangle RK|/|RK|\to0$. These classes span a dense subspace
of $L^2$, because orthogonality to all the differences implies
invariance. Indeed, testing against bounded $g$ identifies each
translate of an orthogonal function with the function itself in
$L^2$. The span is dense in $L^p$ as well since $\mathbb S$ is
a probability law and $p<2$. The oscillation
of the averages of $f$ is bounded by twice the maximal function
of the error of any such approximation. This proves almost sure
convergence for every $f\in L^p$. The same approximation and the
contraction bound for $A_R$ give convergence in $L^p$. The limits
for $K$ and the unit ball agree because they agree on the dense
subspace.

Apply this to $f(v)=v(0)^3$. The ball limsup is one under
$\mathbb S$ by construction, so the common limit is one. Taking
expectations proves the remaining identity
in~\eqref{eq:stationary-profile}. Undoing the scaling and the positive
weight gives the asserted convergence under $\mathbb Q$ on $d>0$.
\end{proof}
\begin{proposition}[Obstruction on the sparse branch]\label{prop:sparse-power}
Write $\langle\cdot\rangle_R$ for the mean on $B_R$. Almost surely on $d=0$ the normalized power
$\langle v^4\rangle_R/(\langle v^3\rangle_R)^{4/3}$ tends to infinity.

\end{proposition}
\begin{proof}
Put $\mu=v^4dz$ and $b_R=(\langle v^3\rangle_R)^{1/3}$.
For a Borel set $A$ of profiles the centered maximal average
\[
 M_A(v)=\sup_{R>0}\frac{\int_{B_R}\mathbf1_A(R_z v)\,d\mu(z)}
                              {\mu(B_R)}
 \quad\text{satisfies}\quad
 \mathbb Q(M_A>\lambda)\le C\mathbb Q(A)/\lambda .
\]
Indeed at finite mass undo the choice of root. These are ordinary
centered ball averages in the measure $u^4dx$ of the indicator
evaluated at each new root. Besicovitch covering gives the bound
for any such measure, also for bounded nonnegative continuous
functions in place of indicators, with their expectation on the right.
For those functions strict exceedance is open in the local uniform
topology. Each fixed-radius numerator is continuous by dominated
convergence, using value zero for the weighted integrand at zeros
of the profile. Hence Portmanteau gives the limit bound. Increasing
continuous minorants for open sets and outer regularity give the claim.

Fix integer $K>1$. The sets
$A_N=\{d=0,\ \sup_{s>N} b_s>1/(3K)\}$ decrease to a null set.
Thus $M_{A_N}\to0$ almost surely. For $z\in B_R$ with
$N/R<v(z)\le K b_R$, rerooting preserves zero mean by ball
inclusions and gives average scale at least $b_R/(2v(z))$ at
radius $2Rv(z)$, so $R_zv\in A_N$. Still lower values contribute
at most $|B_1|N^4/R$ to the power. Sending $R$ then $N$ to
infinity shows that the fraction of power below $K b_R$ tends to
zero. If normalized power stayed below $L$ on a subsequence,
H\"older would make the normalized mass below that cutoff tend to
zero there, while the mass fraction above is at most $L/K$.
Take $K>L$.
\end{proof}

\section{The coefficient of the mass error}\label{sec:rate}

For a fixed mass threshold $M$, integrate the indicator of an
active cell over time before estimating its volume. The result
depends on the first spatial scale at which the rescaled density
fills a cell of mass $M$. This keeps the local density and the
geometry of the cell in the same integral.

\subsection{Localization by random spheroids}

We shall average a second cut over all translates of a random
window. The shape distribution serves two purposes. All windows
have the same volume, and averaging their overlaps makes the
lost interaction a positive semidefinite kernel.
The diagonal of this kernel determines the cost of the cut.
A ball alone gives an oscillating Fourier transform for the lost
kernel. Mixing shapes lets us enforce positivity while keeping
the volume fixed.

\begin{lemma}[Spheroidal windows]\label{lem:spheroids}
There is a probability law on centered spheroids $S$ of volume
$\pi/6$ with the following property. For each $L>0$, average
the translates $B=z+LS$ with measure $dz/|LS|$ and average over
$S$, writing $\mathcal W_L$ for this combined integral. Then
\[
 \mathcal W_L\Delta_{D\cap B}\le
 \Delta_D+\frac{c_{\rm sph}}{(\pi/6)^{1/3}}\frac{m(D)}{L},
 \qquad c_{\rm sph}<.72560 ,
\]
for every restriction to $D$ of a finite optimizer.
\end{lemma}
\begin{proof}
Take uniformly rotated ellipsoids of diameters $(s,s,s^{-2})$,
$s>1$. The integrated weight of windows containing one point is
one. For a pair at distance $r$ the weight is the fraction of
overlap of a window with its translate by the pair vector.
A linear change to a ball and integration of two spherical caps
give $1-3h/2+h^3/2$ for $h=r/(Lu)\le1$ and zero otherwise,
with effective diameter $u=s/\sqrt{1+(s^6-1)\tau^2}$, where $\tau$
is the absolute cosine to the short axis, uniform on $[0,1]$.
Use $m=212/25$, $\alpha=(m-1)/2$ and unnormalized shape measure
$2\alpha\sqrt{s^6-1}\,s^{-m-1}ds$. Changing variables first from
$\tau$ to $u$ and then to $t=u^2/s^2$ yields the diameter density
\[
 f(u)=\alpha u^{-m-1} B_{\min(1,u^3)}(\alpha,1/2),\qquad
 B_x(a,b)=\int_0^x t^{a-1}(1-t)^{b-1}\,dt .
\]
Write $B=B_1$, $b=\alpha B(\alpha,1/2)$ and $\mathfrak m_{n}=\int u^n f(u)\,du$.
Interchange integrals to obtain
$\mathfrak m_{n}=\alpha B(\alpha+(n-m)/3,1/2)/(m-n)$ for $n=-1,0$.
Normalize by $\mathfrak m_{0}$. At unit scale the lost Coulomb kernel for
each $u$ is the potential of uniform probability on a ball of
\emph{radius} $u$, by dividing one minus the overlap fraction by $r$.
Its diagonal is $3/(2u)$.
The power term is unchanged by averaging.
For the lost kernel $K_L$, expanding the energy of the empirical
measure on $D$ minus its mean gives
\[
 \mathcal W_L\Delta_{D\cap B}-\Delta_D
 =\tfrac12 m(D)K_L(0)
 -\tfrac12\mathbb E\iint K_L(x-y)\,d\sigma_D(x)d\sigma_D(y),
\]
where $\sigma_D=\sum_{x\in X\cap D}\delta_x-\rho\mathbf1_D\,dx$.
Since $K_L(r)=K_1(r/L)/L$, the diagonal gives
\[
 c_{\rm sph}=(\pi/6)^{1/3}\frac{3 \mathfrak m_{-1}}{4 \mathfrak m_{0}} .
\]
It remains to show positivity of the averaged kernel as a quadratic
form. The ball transform in angular frequency gives exactly the sign of
\[
 J(k)=\int_0^\infty[\operatorname{sinc}(ku)-\cos(ku)]f(u)\,du/u^2
 \qquad(k>0).
\]
These Fourier identities hold distributionally by the probability
mixture and local integrability of $|k|^{-2}$ in three dimensions.
Gaussian smoothing and continuity of the bounded kernel then allow
finite measures, including the empirical diagonal.

Appendix~\ref{app:spheroid} proves $J(k)>0$ for every $k>0$.
The fluctuation term can therefore only reduce the cost of the cut.
The choice $m=212/25$ leaves little room in the diagonal estimate.
The same appendix gives
\[
 .72559881<c_{\rm sph}<.72559882,\qquad
 .002319<\min_{2\le k\le36}J(k)<.002320 .
\]
This minimum concerns the intermediate frequencies.
As $k\downarrow0$, $J(k)\sim k^2\mathfrak m_0/3$ by dominated
convergence.
\end{proof}

\subsection{The cost of windows with excess mass}

\begin{theorem}[Dependence on the limiting density]\label{thm:root-rate}
Let $\mathbb Q$ be any subsequential limit from
Theorem~\ref{thm:rooted-compactness}, and let $d$ be as in
Proposition~\ref{prop:root-average}. Then
\begin{equation}\label{eq:root-rate}
 \limsup_{M\to\infty}M^{1/3}(C_*-C(M))
 \le c_{\rm sph}\,\mathbb E_{\mathbb Q}d
 = c_{\rm sph}\,\mathbb E_{\mathbb Q}d^4
 \le c_{\rm sph}\,\mathbb Q(d>0).
\end{equation}
If the limsup equals $c_{\rm sph}$, every such law is concentrated on
$v\equiv1$. If one such law gives $d=0$ almost surely, both
errors in~\eqref{eq:asymptotic} are of smaller order than the
inverse cube root of the corresponding particle number.
\end{theorem}

We first express the cost of stopping in terms of an inverse
radius. For the sharper bound, fix $M>1$ and a small $\epsilon>0$,
choose a preliminary threshold $H\in[M^2,2M^2]$, and pass to
the profile limit $j\to\infty$. Only then do we let $M\to\infty$
and finally $\epsilon\downarrow0$.

Pass to a subsequence giving $\mathbb Q$. Independently sample
the cell $\mathcal K$ and put
\[
 R_M=R_M(v,\mathcal K)=
 \sup\left\{R>0:\int_{R\mathcal K}v^3\le M\right\},
 \qquad 1/\infty=0.
\]
Use the optimizer of mean $m_j>M$ in~\eqref{eq:stop}. Since
the stopped cells each have mass at most $M$, we get
\[
 C(m_j)-C(M)\le \frac1{2I}\int_0^\infty A(t)\,dt
 =\frac12\mathbb E_{\mathbb Q_j,\mathcal K} R_M^{-1}.
\]
Indeed, at a fixed point $x$ with $h=u(x)>0$ the mass of its
cell at time $t$ has the law of $\int_{(h/t)\mathcal K}v^3$.
For the time integral of the probability we may use the same
$\mathcal K$ at every time. The set of active times in this
representation has length $h/R_M$. Multiplication by $\rho(x)/I$
gives precisely the sampling density $u(x)^4/I$.

For fixed $\mathcal K$, at every strictly positive continuous
profile the integral over $R\mathcal K$ increases continuously
and strictly with $R$. Hence $R_M^{-1}$ is continuous there for
locally uniform convergence, by bracketing the crossing with
strict inequalities. If the total mass is at most $M$, all
finite radii have mass strictly below $M$ and the same conclusion
holds with inverse zero. Write $L=\sup_{z\in\mathcal K}|z|$. Then
\[
 M^{1/3}R_M^{-1}\le
 (4\pi/3)^{1/3}L\,\mathcal M(v)^{1/3}.
\]
For finite $R_M$ use the enclosing ball of radius $LR_M$ at the
crossing. The right side has uniformly bounded fourth moment by
independence, the exponential tail of $L$ and~\eqref{eq:profile-maximal}.
These inverse radii control the cost of the last cut. In particular
$M^{1/3}/R_M\to0$ on $d=0$ under $\mathbb Q$, since $R_M\to\infty$
and $M/R_M^3$ is the integral average times $|\mathcal K|$,
which tends to zero by Proposition~\ref{prop:root-average}.

Fix $0<\epsilon<1$ and a preliminary threshold $H>M$. Start with
a finite optimizer of mean $m_j>H$, and stop the planes at $H$.
For every resulting full cell $D$ of positive mass, set
\[
 b_D^3=m(D)/|D|,\qquad
 L_D^3=\frac{6(1-\epsilon)M}{\pi b_D^3}.
\]
Average the windows at $L=L_D$. If $m(D\cap B)>M$, apply a fresh
independent plane process to this restriction, stopping at $M$.

At the power-sampled point $x$, put $h=\rho(x)^{1/3}$,
$v(z)=\rho(x+z/h)^{1/3}/h$, and $\beta=b_{D(x)}/h$.
Conditionally on a window containing $x$ its shape $S$ still
has the law of Lemma~\ref{lem:spheroids}, and in root coordinates
the window is
\[
 W_\beta=\frac1{\beta}
 \left(\frac{6(1-\epsilon)M}{\pi}\right)^{1/3}(S-Z),
 \qquad Z\text{ uniform on }S .
\]
We use the same notation for a limiting profile, taking $\beta^3$
to be the average of $v^3$ over the cell of the origin when its mass
first falls to $H$ or below. In each case define the overshoot cost
\[
 U_M=\frac{M^{1/3}}{R_M(v,\mathcal K)}
       \mathbf1_{\{\int_{W_\beta}v^3\ge M\}} .
\]
The cell $\mathcal K$ here is independent of the preliminary planes,
the window shape and location, and the profile.

\begin{lemma}[Cost of the three cuts]\label{lem:window-cost}
For $m_j>H>M>1$ and $0<\epsilon<1$,
\begin{equation}\label{eq:window-cost}
 M^{1/3}(C(m_j)-C(M))\le
 k_0(4M/H)^{1/3}
 +\frac{c_{\rm sph}}{(1-\epsilon)^{1/3}}\mathbb E_j\beta
 +\tfrac12\mathbb E_j U_M ,
\end{equation}
where $\mathbb E_j$ averages over $\mathbb Q_j$ and the auxiliary
random variables. For almost every $H>M$ the estimate also holds
with $C_*$ in place of $C(m_j)$ and $\mathbb Q$ in place of
$\mathbb Q_j$.
\end{lemma}
\begin{proof}
Every final piece has deficit at least $(C_*-C(M))$ times its power.
The total weighted power is exactly the original $I$.
The first term uses~\eqref{eq:active}. For the second,
Lemma~\ref{lem:spheroids} charges the diagonal at scale $L_D$.
Dividing by $I$ and using $u(x)^4/I$ as the sampling density
converts this charge to the claimed term because
\[
 \frac{M^{1/3}}{(\pi/6)^{1/3}L_{D(x)}u(x)}
 =\frac{\beta}{(1-\epsilon)^{1/3}} .
\]
For the third, at each point of an oversize window the active
time integral is bounded by the one for the full original density.
Restriction only decreases cell mass. Enlarging $D\cap B$ to
$B$ in the indicator can only increase the cost.

For the limit at fixed $M,H$, couple the profiles for almost sure
local uniform convergence. Conditional on $x$, dividing plane
time by $u(x)$ in the rescaled coordinates restores the original
process. Thus we can use the same independent planes for all $j$.
The limiting cell has only countably many successive masses,
so almost every deterministic $H$ avoids all of them almost surely.
By infinite total mass and strict crossing, only finitely many
cells need to be compared on a compact interval of positive times
bracketing the crossing. Their masses converge, hence the stopped
cell eventually agrees with the limiting one. We detail this
argument again in Proposition~\ref{prop:cell-energy}.

Consequently $\beta$ converges almost surely. Moreover
\[
 \mathbb E_j\beta^4\le1
\]
since integrating over the sampled point gives
$\sum_D b_D^4|D|/I\le1$ by Jensen. Thus the expectations converge
and $\mathbb E\beta^4\le1$ in the limit. Use a common independent
$(S,Z,\mathcal K)$ in the coupling. The limiting $\beta$ is positive
and the spheroid boundary has zero volume, so the window masses
converge. The closed inequality in $U_M$ gives the required upper
bound on the limit superior of the indicators. Continuity of the
inverse radius and its uniform fourth moment bound allow truncation
and passage to the upper limit in expectation.
\end{proof}

For each $M>1$ choose an admissible $H=H(M)\in[M^2,2M^2]$.
From now on all expectations use the limiting law $\mathbb Q$.

\begin{lemma}[Mean density in the preliminary cell]\label{lem:window-mean}
As $M\to\infty$, $\beta\to d$ in $L^1$. Along any sequence
$M\to\infty$ the cells can be coupled so that the convergence
also holds almost surely.
\end{lemma}
\begin{proof}
Along any sequence $M\to\infty$ couple the preliminary cells using
$H^{1/3}C_t$ for a single plane process with time reparametrized.
Here $C_t$ is the cell of the origin at time $t$. Scaling space
by $H^{1/3}$ and time by $H^{-1/3}$ preserves the law of the
plane process.
For every fixed cell shape on this path the spatial average on
its dilates tends to $d^3$, by the convex-body averaging argument
of Proposition~\ref{prop:root-average} and independence. There are only countably many shapes,
locally finitely many at positive times. If $d>0$, bracket the
crossing between two positive times with volumes strictly above
and below $1/d^3$. Among the finitely many candidate cells every
mean converges to $d^3$. If $d=0$, the mass of $H^{1/3}C_t$
is $o(H)$ at each fixed positive rational time. The stopped cell
then contains this cell, so $\limsup\beta^3\le1/|C_t|$. Send
$t\downarrow0$. This proves almost sure convergence on the coupling.
The fourth moment bound in Lemma~\ref{lem:window-cost} gives
convergence in mean.
\end{proof}

\begin{lemma}[Vanishing overshoot cost]\label{lem:window-overshoot}
For every fixed $0<\epsilon<1$ we have $\mathbb E U_M\to0$.
\end{lemma}
\begin{proof}
Use the coupling of Lemma~\ref{lem:window-mean} along any sequence,
keeping $(S,Z,\mathcal K)$ fixed.
For $d>0$, the window is a diverging dilate of a fixed independent
spheroid containing zero in its interior, almost surely. Therefore
by Proposition~\ref{prop:root-average},
\[
 \frac1M\int_{W_\beta}v^3
 =\frac{1-\epsilon}{\beta^3}
 \frac1{|W_\beta|}\int_{W_\beta}v^3
 \longrightarrow 1-\epsilon<1 .
\]
Hence the indicator eventually vanishes. For $d=0$ the prefactor
$M^{1/3}/R_M$ tends to zero regardless of the indicator.
The uniform fourth moment bound for this prefactor proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:root-rate}]
Apply the limiting version of~\eqref{eq:window-cost}. The first
cost vanishes since $H\ge M^2$. Lemmas~\ref{lem:window-mean}
and~\ref{lem:window-overshoot} leave the upper bound
$c_{\rm sph}\mathbb E_{\mathbb Q}d/(1-\epsilon)^{1/3}$.
Letting $\epsilon\downarrow0$ gives the first inequality
of~\eqref{eq:root-rate}.

On a branch of positive probability with $d>0$, the identity
$\mathbb E_{\mathbb S}v(0)^3=1$ reads
$\mathbb E_{\mathbb Q}d=\mathbb E_{\mathbb Q}d^4$.
It also holds if $d=0$ almost surely. Applying H\"older on
$\{d>0\}$ gives
\[
 \mathbb E_{\mathbb Q}d\le
 (\mathbb E_{\mathbb Q}d^4)^{1/4}\mathbb Q(d>0)^{3/4},
\]
as required. Equality with $c_{\rm sph}$ in the limsup forces
$\mathbb Q(d>0)=1$ and $d=1$ almost surely. Then
$\mathbb S=\mathbb Q$ is translation invariant. Since $v(0)=1$,
a countable dense set and continuity force $v\equiv1$. The last
assertion follows by completion to fixed count.
\end{proof}

\section{Stationary profiles and the uniform electron gas}\label{sec:uniform}

We kept only the density when taking local limits. To recover energy
information, we optimize anew at that density on each bounded cell.
The first step is to bound the cost of this restriction. The second
is to compare the resulting energy with the one at density one.

Let $\mathbb S$ be any stationary law from
Proposition~\ref{prop:root-average}. We may also condition it on any
translation-invariant Borel event of positive probability. Write
$\mathbb T$ for either choice. The ball averages of $v^3$ still
converge to one in $L^{4/3}$ under $\mathbb T$, so stationarity gives
\[
 \mathbb E_{\mathbb T}v(0)^3=1,\qquad
 \gamma=\mathbb E_{\mathbb T}v(0)^4-1\ge0 .
\]
This excess measures the deviation from a constant profile.
The estimates below are uniform in the probability of the event.

\subsection{Optimal energy on a typical cell}

For a nonnegative density $\sigma\in L^{4/3}$ with bounded support put
\[
 F(\sigma)=\sup_{P:\rho_P=\sigma}G(P),\qquad
 \delta_v(D)=C_*\int_D v^4-F(v^3\mathbf1_D).
\]
Here zero density has zero gain. The deficit is nonnegative by
Theorem~\ref{thm:first-mass}. For $0\le\tau\le\sigma$,
\begin{equation}\label{eq:thinning}
 0\le F(\sigma)-F(\tau)\le D(\sigma)-D(\tau).
\end{equation}
For the first inequality add an independent Poisson process of
intensity $\sigma-\tau$. Its gain is zero and the cross terms
cancel. For the second, retain particles independently with
probability $\tau/\sigma$ wherever $\sigma>0$. This can only
decrease the pair cost. Comparing two densities through their
minimum and using~\eqref{eq:mass-hartree} gives continuity of $F$
in $L^{4/3}$ on each bounded region. In particular the cell
functionals are measurable, by restricting first to balls and
then exhausting space.

\begin{proposition}[Energy at a fixed plane time]\label{prop:cell-energy}
Independently of the profile, run the plane process of
Section~\ref{sec:planes} and put $C_t=C_t(0)$. For every $t>0$,
\[
 0\le\mathbb E_{\mathbb T,\rm planes}
     \frac{\delta_v(C_t)}{|C_t|}\le \frac t2 .
\]
\end{proposition}

\begin{proof}
\emph{Stopping at a fixed mass.}
Write $I_v(D)=\int_D v^4$ and let $D_M$ be the cell of the origin
when its mass $\int_{D_M}v^3$ first falls to $M$ or below.
For a finite optimizer of mean $m_j>M$ sample $x$ with density
$u^4/I$ as in Theorem~\ref{thm:rooted-compactness}. Averaging
$\Delta_{D_M(x)}/I_{D_M(x)}$ over this point gives the sum of the
stopped deficits divided by $I$. Moving to the coordinates
$z=u(x)(y-x)$ divides both energies and the power integral by
$u(x)$ and leaves mass unchanged. Conditional on $x$, the planes
have the original law after division of time by $u(x)$. Optimizing
in the stopped cell can only lower its deficit. Thus
\begin{equation}\label{eq:rootloss}
 \mathbb E_{\mathbb Q_j,\rm planes}
 \frac{\delta_v(D_M)}{I_v(D_M)}
 \le C_*-C(m_j)+e_M,\qquad e_M=k_0(4/M)^{1/3},
\end{equation}
by~\eqref{eq:stop} and~\eqref{eq:active}. Zero-mass cells are
never sampled.

Couple the profiles along the defining subsequence to converge
locally uniformly almost surely by the Skorokhod representation
theorem, using the same independent planes. By Proposition~\ref{prop:infinite-mass}
the limiting profile has infinite mass almost surely. The origin cell contains every
fixed ball eventually as time decreases to zero and shrinks to zero
as time increases to infinity. On each compact interval of positive
times only finitely many planes change this bounded cell. By Fubini,
for almost every deterministic $M$ almost surely none of its
successive masses equals $M$. For such $M$, bracket the crossing by
two positive times with strict mass inequalities. Between them
there are only finitely many candidate cells. Local uniform
convergence on the larger cell gives convergence of all their
masses, so every comparison with $M$ eventually has the same
sign. The stopped cell is therefore eventually the same. By
\eqref{eq:thinning} the quotient converges there and its denominator
is positive since $v(0)=1$ and the cell contains a neighborhood
of zero. Fatou's lemma for the nonnegative quotients
in~\eqref{eq:rootloss} now gives
\[
 \mathbb E_{\mathbb Q,\rm planes}
 \frac{\delta_v(D_M)}{I_v(D_M)}
 \le e_M .
\]

\emph{Changing the spatial law.}
Let $A$ be the conditioning event, or the whole profile space,
and let $Z_A$ be the integral of $d^4$ under $\mathbb Q$ over
$\{d>0,\ D_{0,d}v\in A\}$. This is positive. The quotient is
unchanged in law under the rescaling, with the corresponding
time change. The new value at the origin is $1/d$. Hence
\[
 \mathbb E_{\mathbb T,\rm planes}
 \left[v(0)^4\frac{\delta_v(D_M)}{I_v(D_M)}\right]\le e_M/Z_A .
\]
For a stationary partition one may replace a nonnegative
translation-covariant quantity at zero by its average over the
cell of zero inside an expectation. Indeed, distribute its value
at each point uniformly over that point's cell. Translation
invariance and Tonelli's theorem equate expected amounts sent
and received per unit volume. First passage gives a stationary
partition since all points in a stopped cell share its history.
The last left side is therefore
$\mathbb E_{\mathbb T,\rm planes}[\delta_v(D_M)/|D_M|]$.

\emph{Continuing to time $t$.}
Average $\mathbf1_{\{m(C_t)\le M\}}\delta_v(C_t)/|C_t|$
over $D_M$, where $m(D)=\int_Dv^3$ and the time-$t$ cell is
taken at each point. If the origin froze after $t$, the indicator
vanishes throughout $D_M$. Otherwise the integral is the sum of
the deficits of its descendants at $t$. Given the profile and
the planes through the stopping time, future planes are independent
by the strong Markov property. For any fixed parent, the one-step
estimate in Lemma~\ref{lem:stop} bounds the expected sum by
$\delta_v(D_M)+t\,m(D_M)/2$. Indeed apply it to any law with
the specified intensity on the parent, optimize on the descendants
and take the infimum of the parent deficit. No choice of a
measurable family of optimizers is needed. Redistributing $v^3$
over the stopped cells therefore gives
\[
 \mathbb E_{\mathbb T,\rm planes}
 \left[\mathbf1_{\{m(C_t)\le M\}}\frac{\delta_v(C_t)}{|C_t|}\right]
 \le e_M/Z_A+t/2 .
\]
For each fixed $A$ let good thresholds $M$ increase to infinity.
Monotone convergence removes the indicator.
\end{proof}

\subsection{Comparison with the uniform gas}

\begin{theorem}[Uniformity criterion]\label{prop:uniform}
Let $\mathbb T$ be a stationary image from
Proposition~\ref{prop:root-average}, optionally conditioned on
a translation-invariant event of positive probability.
With $\gamma=\mathbb E_{\mathbb T}v(0)^4-1$ we have
\[
 0\le g=C_*+e_{\rm UEG}\le 5.2\gamma^{1/3}.
\]
In particular $C_*=-e_{\rm UEG}$ if a sequence of these laws has
$\gamma\to0$, even if the conditioning probabilities tend to zero.
\end{theorem}

We compare the same cell at two densities. At density one, a
large cube filled with whole cells gives the thermodynamic bound.
For a fluctuating density the error grows with the cell volume,
so we will choose the plane time only after estimating this error.

\begin{lemma}[Uniform gas on a plane cell]\label{lem:uniform-cell}
For every $t>0$ the cell $C_t$ containing the origin satisfies
\begin{equation}\label{eq:uniform-cell}
 \mathbb E_{\rm planes}\frac{F(\mathbf1_{C_t})}{|C_t|}
 \le -e_{\rm UEG}\le C_* .
\end{equation}
\end{lemma}
\begin{proof}
For a cube $Q_R$ of side $R$, the grand-canonical thermodynamic
limit~\cite[Theorem~3.1]{LLS18} gives
$F(\mathbf1_{Q_R})/|Q_R|\to-e_{\rm UEG}$. In particular
$0\le-e_{\rm UEG}\le C_*$.
Superpose independent laws on all whole cells inside $Q_R$ and
fill the remainder with an independent Poisson process. Additivity
of the gain under independent superposition bounds the sum of
their optimal gains by $F(\mathbf1_{Q_R})$. Divide by $|Q_R|$,
take expectations and integrate over the point of observation.
By stationarity the resulting left side is the expectation in
\eqref{eq:uniform-cell} with the integrand multiplied by the
fraction of $x\in Q_R$ with $x+C_t\subset Q_R$. This tends to one
for every bounded cell. The integrand is bounded by $C_*$, proving
the claim.
\end{proof}

\begin{lemma}[Cost of density fluctuations]\label{lem:fluctuations}
Let $D$ be a fixed bounded Borel set of volume $V>0$. For every
law $\mathbb T$ as in Theorem~\ref{prop:uniform},
\[
 \frac{\mathbb E_{\mathbb T} F(v^3\mathbf1_D)}{V}
 \le \frac{F(\mathbf1_D)}{V}+(9V^{2/3}+21)\gamma .
\]
\end{lemma}
\begin{proof}
Write $\langle\cdot\rangle$ for the volume average over $D$ and put
\[
 H(s)=3s^4-4s^3+1=(s-1)^2(3s^2+2s+1),\quad
 X=\langle H(v)\rangle,\quad \sigma=v^3\mathbf1_D,\quad
 \sigma'=\mathbf1_{\{X\le1\}}\sigma .
\]
Then $\mathbb E_{\mathbb T}X=3\gamma$. We discard entire draws
with $X>1$ before averaging the Hartree energy, which need not
have finite expectation for $\sigma$. On these draws,
$\langle v^4\rangle\le X+19/8\le27X/8$, since
$4s^3-2s^4\le27/8$. When $X\le1$, we have
$3\langle v^4\rangle\le4\langle v^3\rangle$, hence
$\langle v^4\rangle^{1/4}\le4/3$.

The minimum expected pair cost $D(\sigma)-F(\sigma)$, understood
as an infimum, is convex by mixing laws and continuous
by~\eqref{eq:thinning}. For the rest of this comparison expectation
is over $\mathbb T$. Since $\bar\sigma=\mathbb E\sigma'\le\mathbf1_D$,
Jensen's inequality on $L^{4/3}(D)$ and Coulomb positivity give
\begin{align*}
 \mathbb E F(\sigma')
 &\le F(\bar\sigma)+\mathbb E D(\sigma'-\bar\sigma)\\
 &\le F(\mathbf1_D)+\mathbb E D(\sigma'-\mathbf1_D).
\end{align*}
Here we extended $D$ to signed densities by the same quadratic
formula. The last line uses~\eqref{eq:thinning} and the identity
obtained by expanding about the mean.

Put $a=\sigma'-\mathbf1_D$. On $X\le1$, the inequality
$(s^3-1)^2\le (1+s^2/2)H(s)$, with difference
$s^2(s-1)^4/2$, and H\"older's inequality yield
\[
 \langle |a|^{4/3}\rangle^{3/2}
 \le X\langle(1+v^2/2)^2\rangle^{1/2}\le (17/9)X .
\]
The same final bound holds on $X>1$ since $a=-1$ in the cell.
Split $k$ at height $1/R$ with $R=V^{1/3}$. Using
$\|(k-1/R)_+\|_2^2=4\pi R/3$ and Young's inequality gives
\[
 D(a)\le \tfrac12\left(R^{-1}\|a\|_1^2+
       \sqrt{4\pi R/3}\,\|a\|_{4/3}^2\right)
 \le 3V^{5/3}X .
\]
Taking expectations and dividing by $V$ costs at most
$9V^{2/3}\gamma$. On the discarded draws use
$F(\sigma)/V\le C_*\langle v^4\rangle\le(27/8)C_*X$.
Their contribution is at most $(81/8)C_*\gamma\le21\gamma$
by $C_*<2$~\cite{LO81}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{prop:uniform}]
Condition on the planes and apply Lemma~\ref{lem:fluctuations}
to $D=C_t$, which is independent of the profile. Since
$\mathbb E |C_t|^{2/3}\le(8\pi)^{2/3}t^{-2}<9t^{-2}$,
Proposition~\ref{prop:cell-energy} and Lemma~\ref{lem:uniform-cell} imply
\[
 C_*(1+\gamma)-t/2
 \le\mathbb E_{\mathbb T,\rm planes}\frac{F(v^3\mathbf1_{C_t})}{|C_t|}
 \le -e_{\rm UEG}+(81/t^2+21)\gamma .
\]
Thus $g\le t/2+(81/t^2+21)\gamma$. The cost of cutting grows
linearly in $t$, while the volume contribution decays as $t^{-2}$.
For $\gamma=0$ let $t\downarrow0$. Put $x=\gamma^{1/3}$.
For $0<x\le3/65$ take $t=7x$. Then
\[
 g/x\le 7/2+81/49+21(3/65)^2<5.2 .
\]
For $x\ge3/65$ use $g\le1.68-1.44=.24=5.2(3/65)$
by~\cite{LO81} and the body-centered cubic trial bound~\cite[(6)]{LLS22}.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
If $\mathbb Q(d>0)>0$, take the unconditioned stationary image.
By~\eqref{eq:stationary-profile} and Theorem~\ref{prop:uniform},
\[
 \mathbb E_{\mathbb Q}d^4
 =\frac{\mathbb Q(d>0)}{1+\gamma}
 \le \frac{1}{1+(g/5.2)^3}.
\]
The inequality holds also if $d=0$ almost surely.
Theorem~\ref{thm:root-rate} now gives~\eqref{eq:asymptotic}.
\end{proof}

\subsection{A necessary condition on individual profiles}

\begin{corollary}\label{cor:spatial-excess}
For every stationary law $\mathbb S$ of Proposition~\ref{prop:root-average}
and every bounded convex body $K$ with zero in its interior, almost surely
\[
 \liminf_{R\to\infty}\frac1{|RK|}\int_{RK}v^4
 \ge 1+(g/5.2)^3 .
\]
In particular a positive gap requires a positive density fluctuation
on almost every such profile, even after averaging over large regions.
\end{corollary}
\begin{proof}
For each positive integer $n$ apply the averaging proof of
Proposition~\ref{prop:root-average} to $\min(v(0)^4,n)$. Its limit
is invariant, since translating the averaging body changes a bounded
average by a quantity tending to zero. Write $Z$ for the increasing
limit of these limits. For every invariant Borel event $A$,
stationarity, bounded convergence and then monotone convergence give
\[
 \int_A Z\,d\mathbb S=\int_A v(0)^4\,d\mathbb S .
\]
One can take the limsup over integer radii for each truncated average
to define $Z$ everywhere as an invariant Borel function.
Theorem~\ref{prop:uniform} applied conditionally on
$\{Z<1+(g/5.2)^3\}$ forces this event to be null.
The full liminf dominates each truncated limit.
\end{proof}

\section{Consequences and open questions}

\paragraph{How many additive constraints are possible?}
Proposition~\ref{prop:invariant-count} gives a lower bound through
the index. The subspace need not consist only of the scores from
Euclidean motions and scaling. An upper bound for optimizers with
singular pair distributions would give a further restriction on the
density at a prescribed value of $C(M)$.

\paragraph{Can the density become uniform?}
If $\mathbb Q(v\equiv1)>0$, the stationary law $\mathbb S$ still
gives positive probability to that profile, since $d=1$ there.
Conditioning on this event gives $\gamma=0$ and hence
$C_*=-e_{\rm UEG}$. More generally, can one make $\gamma$
arbitrarily small by choosing the limiting law and the invariant
event? Only the one-body density enters this criterion. Identifying
a minimizing arrangement of particles for the uniform gas is a
separate problem.

\paragraph{Is the exponent sharp?}
By Theorem~\ref{thm:root-rate}, a single
limit with $d=0$ almost surely would give $C_*-C_N=o(N^{-1/3})$.
It would supply no stationary law by the construction above.
Such a profile would still have infinite mass and could not decay
as $o(1/|z|)$ by Proposition~\ref{prop:root-shell}.
Conversely, a positive limsup in~\eqref{eq:asymptotic} for the
fixed-count problem would force $\mathbb Q(d>0)>0$ for every
limit considered here. We have no matching lower bound for the
finite-particle error.

\paragraph{How much is lost in estimating the coefficient?}
The finite-mean estimate $k_0<1.23386$ comes from estimating a moment of a random
volume. To estimate the slack we sampled $65\,536$ independent
cells. Orienting the normals outwards gives uniform directions
and Poisson distances of rate four. We intersected the first
$32$ half-spaces with the cube $[-R,R]^3$, where $R$ is the last
distance. We doubled the number of planes until every vertex lay
strictly inside $B_R$. At that point neither the cube nor any
later plane can change the cell. We used PCG64 with seed $20261231$
and computed volumes from the convex hulls of the vertices.
For each new block we drew all exponential spacings first, then
normalized independent standard Gaussian triples for the directions.
\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & Sample mean & Standard error\\
\midrule
$|\mathcal K|$ & $24.8999$ & $0.1544$ \\
$|\mathcal K|^{1/3}/2$ & $1.2190$ & $0.0022$ \\
$|\mathcal K|^{1/3}/2-(|\mathcal K|-8\pi)/80$ & $1.2219$ & $0.0011$ \\
\bottomrule
\end{tabular}
\end{center}
The last row uses $\mathbb E|\mathcal K|=8\pi$ to reduce variance.
It suggests that the proved upper bound exceeds $k_0$ by about
$1\%$. The errors quantify sampling variability only. No numerical
estimate enters the proof. Even an exact evaluation of $k_0$ would leave open whether
the stopping estimate is sharp. Equality of the fixed-count
limsup with $c_{\rm sph}$ would force every limiting profile to be
constant by Theorem~\ref{thm:root-rate}.

\appendix
\section{Contact moments for the zero cell}\label{app:erosion}

We complete the proof of Lemma~\ref{lem:volume}. Retain its
notation for the contact observables $X$ and the cell volume $V$.

\subsection{One and two observation points}

Stationarity moves the first integration point to zero under the
brackets. Indeed translate by $-x$ and integrate the old origin
over the same cell, cancelling $1/V$. A second point at distance
$r$ must belong to that cell. For erosion at both points the void
probability is $e^{-4t-r}$, and for erosion only at the first it is
$e^{-4t-(r-t)_+^2/r}$. These follow by integrating respectively
$4\max(t,t+r\omega_3)$ and $4\max(t,r\omega_3)$ against uniform
probability on directions.

Use Poisson factorial moments to insert the indicated contacts.
For $-1\le u\le1$ let $P(u)$ be the integrand's expectation for
marks of intensity $4\mathbf1_{\omega_3\le u}d\omega$. Thus the
coordinates are $1,2+2u$ and the integral of $H$ against two copies
of this intensity. For the last expand the dot product at polar
cosines $x,y$ as $xy+\sqrt{(1-x^2)(1-y^2)}\cos\phi$ and average
the even powers of the cosine by $A_j=\binom{2j}j/4^j$ for power
$2j$. Put $a=P(0)=(1,2,6435/32768)^t$, $b=P(1)=(1,4,2)^t$.
A nonshared contact at the first point has in the limit cap
$u=0$ against an eroded second point and $u=\min(1,t/r)$ against
an ordinary point. A shared contact has intensity $2/r$ in the
equatorial direction law, by changing offset and polar cosine
$(l,x)$ to $(l,l-rx)$. These intensities are bounded before passage
to the limit by $4$ and $2/r$ respectively, integrable with the
void factors and radial volume even for two shared contacts.

With $d=(0,1,1/2)^t$ and $e_3$ the last unit vector, one obtains
as $\epsilon\downarrow0$
\begin{align*}
 \langle X\rangle&\to e^{-4t}b,\qquad
 \langle XX^t\rangle\to8\pi e^{-4t}K,\quad
 K=aa^t+dd^t+4A_{14}e_3e_3^t,\\
 \langle VX\rangle&\to8\pi e^{-4t}Y(t),\qquad
 Y(t)=t^3 b/6+\tfrac12\int_t^\infty r^2e^{-(r-t)^2/r}P(t/r)\,dr .
\end{align*}
For one shared plane either slot can carry it, giving last coordinate
$2\cdot 2\int_{-1}^1 H(z)\,dz/2=1/2$ by equatorial symmetry.
Two shared planes admit two matchings. Against $r^2e^{-r}/2$ the
means of $2/r$ and $2(2/r)^2$ are one and four.

\subsection{Integration over the hinge parameter}

Take the contact limit in the integrated linear and quadratic
terms for each fixed bin. This only uses the moments just
computed, since the hinge comparison is valid for each $\epsilon>0$.
For the exact check \path{certificate/erosion.py} set $y_i=(51/50)^i/8$.
Below $y_0^3$ use $T=V$, above $y_{204}^3$ use zero, giving upper contributions
$6y_0$ and $12\pi/y_{204}^2$ before multiplication by $2/27$.
In each bin from $y^3=y_i^3$ to $z^3=y_{i+1}^3$ the weight is
$3(y^{-2}-z^{-2})/2$ and mean $\bar s=2y^2z^2/(y+z)$.
Round $y(.11+.00152i)$ to the nearest $10^{-4}$ for $t$.
For a lower enclosure $w$ of $Y(t)-\bar s b/(8\pi)$ solve $Kc=w$,
using the trailing system with first coordinate zero if the first
entry was negative. Verify $c\ge0$. The mean hinge square under the
brackets is at least $8\pi e^{-4t}(2c^tw-c^tKc)$.

To enclose $Y$, minorize $e^{-t^2/r}$ by its degree 29 series,
using $P\ge0$. Integrate powers with
$G_j=t^j e^t\int_t^\infty r^{2-j}e^{-r}dr$.
Start at $t^2+2t+2,t(t+1),t^2$ and $G_3$, then use
$G_{j+1}=(t^3-tG_j)/(j-2)$ for $j\ge3$.
For $G_3$ split the integral at 64, bounding the tail by
$e^{-64}/64$. Integrate the series for $(e^{-r}-1)/r$ using
degrees 260 and 40 of the exponential at 64 and $t<4$, with
first omitted term bounds. Reduce logarithms to $[1,2]$ and use
31 terms of the inverse hyperbolic tangent series with geometric
tail. Degree 40 for $e^t$ costs at most $2\cdot4^{41}/41!$.
The verifier propagates an enclosure of radius $10^{-16}$ for
$G_3$, rounds the lower moments and survival down to $10^{-17}$
and bounds $\pi$ by Machin's identity. The resulting upper sum
gives both comparisons.

\section{Fourier positivity for the spheroidal windows}\label{app:spheroid}

With the diameter density $f$ of Lemma~\ref{lem:spheroids}, we
bound its moments and prove $J(k)>0$ on three frequency ranges.
The following rational checks are in \path{certificate/spheroid.py}.
Use $.9329169<\mathfrak m_{0}<1$, $\mathfrak m_{-1}<1.1198128$ and
$3.54391<b<3.54392$.
Using the full rational moment enclosures computed below and
$3.141592653<\pi<3.141592654$ in the cube of the diagonal
coefficient gives $.72559881<c_{\rm sph}<.72559882$.

\paragraph{Low frequencies.}
For $0<k\le2$, write the bracket in $J(k)$ as
$ku\int_0^1 t\sin(kut)\,dt$. It is at least $(ku)^2/6$ up to
$ku=2$ and nonnegative through $\pi$. Thus
$J(k)\ge k^2(\mathfrak m_{0}-b/m)/6-2b(k/\pi)^{m+2}/(m+2)>0$.

\paragraph{Intermediate frequencies.}
For $2\le k\le36$, truncate at $L=(103/100)^{25}$, paying at most
$b(1+1/(2L))L^{-m-2}/(m+2)<.000182$. The moments on $(0,L)$ are
\[
 \mathfrak m_{n}(L)=\frac{\alpha B(\alpha+(n-m)/3,1/2)-bL^{n-m}}{m-n}
\]
by integrating with the beta variable first. For $k=i/12$,
$24\le i\le432$, check
\[
 \sum_{j=1}^{150}\frac{(-1)^{j+1}2j k^{2j}}{(2j+1)!}
 \mathfrak m_{2j-2}(L)>.00231.
\]
Use the cosine expansion through degree 301 also under
$\operatorname{sinc}(x)=\int_0^1\cos(tx)\,dt$.
The error is at most $2\mathfrak m_{0}90^{302}/302!$ since $36L<90$ and
$L>1$. Linear interpolation costs at most
$4\mathfrak m_{0}/(3\cdot8\cdot12^2)<.00109$ by bounding the second derivative.
For the beta enclosures reduce the first parameter $a$ to $(0,1]$
by recurrence and split the integral at $1/2$. Integrate 300
binomial terms on each side, bounding each tail by twice its first
term. Enclose powers of two by integer powering on a $10^{-80}$
mesh and round down in the scaled Horner evaluation.

\paragraph{The intermediate minimum.}
The coarse grid suffices for positivity. To locate the margin
more precisely, use the same lower comparisons outside $(6,7)$,
including both endpoints. After the tail, Taylor and interpolation
errors they give $J>.002319$ there. On $[6,7]$ replace $L$ by
$L^3$ and the step by $1/1024$. Since $7L^3<90$, the Taylor
remainder bound is unchanged. The tail bound gains a factor
$L^{-2(m+2)}$, and the interpolation error is at most
$\mathfrak m_0/(6\cdot1024^2)$. The lower grid comparisons after
all three errors exceed $.002319$. At $k=6580/1024$ apply the
same downward rounding to the series for $-J$, reversing the
signs before choosing the moment endpoints. Including the tail
and Taylor errors gives $J(k)<.002320$.

\paragraph{High frequencies.}
For $k\ge36$ set $\delta=(9-m)/2=.26$. Integrating by parts gives
\[ kJ=\int (f/u)'\sin(ku)\,du/u . \]
On $0<u<1$ the binomial series gives
\[
 (f/u)'/u=\sum_{n\ge0} c_n(3n+1-\delta)u^{3n-1-\delta},
 \qquad c_n=\frac{\alpha\binom{2n}n}{4^n(\alpha+n)},\quad
 \sum c_n=b .
\]
Extend the $n=0$ term to infinity. Its sine integral equals
$(1-\delta)\Gamma(1-\delta)\sin(\pi\delta/2)k^\delta/\delta>3.48$
by one integration by parts and the exponentially damped gamma
integral. For the lower bound integrate the degree 13 Taylor
minorant of $e^{-x}$ on $[0,4]$ against $x^{-\delta}$ to get
$\Gamma(1-\delta)>1.22$, and use $\sin(\pi\delta/2)>.396$.
The correction on $u>1$ is
$-(1-\delta)u^{-1-\delta}-b(m+2)u^{-m-4}$.
Each power is a probability mixture of exponentials in $u-1$
by the gamma integral, so the correction costs at most
$(1-\delta+b(m+2))/k<1.053$. The interior terms $n\ge1$ cost
at most $\sum c_n(1+1/(3n-\delta))$ over those indices by absolute
integration. Bound the reciprocal by $1/(6-\delta)$ from $n=2$
onward, then subtract for $n=1,2,3$ the savings
$c_n(1+1/(3n-\delta))(1-2(3n-\delta)/36)$ from integration by
parts. This leaves less than $2.312$, proving positivity.

\section*{Declarations}
\subsection*{Use of artificial intelligence}
OpenAI Codex assisted with mathematical exploration, drafting,
proof review and implementation of the exact checks.

\subsection*{Competing interests}
The author declares no conflict of interest.

\subsection*{Data and code availability}
The arXiv and Hexagon source packages include the verification files under
\path{anc/}. The Zenodo DOI is
\href{https://doi.org/10.5281/zenodo.25840923}{10.5281/zenodo.25840923}.
The checks of Lemmas~\ref{lem:volume} and~\ref{lem:spheroids}
use \path{certificate/erosion.py} and \path{certificate/spheroid.py},
respectively. Both files include their inputs and run without
arguments. For the independent
sampling illustration run \path{tools/zero_cell.py} without
arguments. It prints the three table rows using NumPy 2.5.5
and SciPy 1.18.1. Neither package is needed for the proofs.

\end{document}